\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,top=29mm,bottom=29mm,left=31mm,right=31mm,headheight=15pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs,array}
\usepackage{microtype,xcolor,fancyhdr}
\definecolor{blue}{RGB}{25,56,82}
\definecolor{green}{RGB}{0,91,86}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=green,urlcolor=green,bookmarksnumbered=true,unicode]{hyperref}
\hypersetup{pdftitle={Unique maximum certificates for finite-field tensor isomorphism},pdfauthor={},pdfsubject={Unambiguous computation and finite linear groups}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{prop}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\GL}{\mathrm{GL}}

\newcommand{\UP}{\mathsf{UP}}
\newcommand{\UAP}{\mathsf{UAP}}
\newcommand{\Fq}{\mathbb F_q}
\newcommand{\Fr}{\operatorname{Fr}}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{blue} Unique maximum certificates for\\[4pt]
finite-field tensor isomorphism\par}
\end{center}
\begin{abstract}
For a system of dense tensors over an explicitly presented finite field, we construct a polynomial-time verifier whose accepted words report divisors of the order of its stabilizer. Exactly one word reports the full order. At that word each equivalent target has exactly one comparison certificate. This holds for general and special linear actions, also with shared spaces, duals, variable tensor order and simultaneous determinant conditions.

It follows that comparison has an ordinary witness with a unique maximum in a polynomial range. Both decisions have smart reductions to Unique-SAT with at most one affirmative answer and globally unambiguous polynomial-time alternating algorithms. A single final negative oracle answer suffices to preserve accepting paths under adaptive comparison and order queries. For smooth geometrically connected source stabilizers we obtain unambiguous comparison over every finite field.

The construction uses the local verification procedures of \emph{Power-of-two witnesses for graph and tensor isomorphism}. We select representations of the simple components by algebraic descent in bounded rank and by a differential in growing classical rank. A permutation test forces each small normal prime subgroup at full order. Separate conjugation actions, together with a commutative algebra accounting for their central kernels, remove the remaining multiplicities.
\end{abstract}

\section{Introduction}\label{intro}
An invertible change of basis between two finite arrays can be checked by matrix arithmetic. The number of correct answers poses a different problem. If there is one change of basis from $X$ to $Y$, composing on the right with a symmetry of $X$ gives another, and this accounts for every answer. To choose a single witness one would like to divide out all those symmetries. The verifier has access to the arrays alone. It has no list of generators of their full stabilizers.

For permutation actions one can postpone this difficulty. Propose a subgroup, verify each generator directly, and prefer larger subgroups. A canonical description of a permutation group and minimization on cosets turn this into an unambiguous choice at the very top. A matrix group over a field of order $q$ can act on $q^n$ vectors even when its defining matrices have only $n^2$ entries. Its natural permutation action does not give comparable tables.

Here we certify different kinds of symmetries in different ways. The record need not include generators for the full stabilizer. Even the certificate that there exists a change of basis can avoid specifying an individual change of basis. The integer attached to a record has a simple interpretation, and its binary length suffices as an objective function.

\subsection{The action and the main theorem}
Let $k=\Fq$ with $q=p^e$ and $p$ prime. The input specifies $p$ in binary and a monic irreducible polynomial of degree $e$ over $\mathbb F_p$. All arrays in a comparison use the same field presentation. Take based spaces $V_i=k^{n_i}$ of positive dimension and put
\[
        A=\prod_i\GL(V_i),\qquad n=\sum_i n_i.
\]
A format is a finite list of ordered tensor products whose slots are $V_i$ or $V_i^*$. Spaces may recur within a product or across the list. A system is a vector in the direct sum of these products. Each $g_i$ acts by the given matrix on a primal slot and by its inverse transpose on a dual slot. We allow equations
\[
          \chi_j(g)=\prod_i\det(g_i)^{a_{ji}}=\delta_j,
          \qquad \delta_j\in k^\times .
\]
The exponents are signed integers in binary. Homogeneous conditions mean $\delta_j=1$ for all $j$. The stabilizer $H_X$ consists of the elements fixing $X$ and satisfying the homogeneous conditions. Put $h_X=|H_X|$. Write
\[
  \mathcal I(X,Y;\delta)=\{g\in A:gX=Y,\ \chi_j(g)=\delta_j\ \text{for all }j\}.
\]
This set is empty or is $gH_X$ for any one of its elements. We call a comparison positive if this set is nonempty. Without equations we have the ordinary action, and individual determinant-one equations give the special-linear action.

Input length charges $n$, the field data, every slot, every entry of the dense tables and the entire system of character equations. This includes variable arity. Applying a matrix successively to each slot takes polynomial time. Sparsely described arrays of exponential dense size are outside this convention. No permutation of named spaces or slots is implicit. Invalid encodings can be recognized in polynomial time, including primality and polynomial irreducibility checks~\cite{AKS,LN}. When a total function is needed use a fixed default on them. All complexity assertions are uniform bit bounds.

\begin{theorem}[Stabilizer and comparison]\label{root}
There are deterministic polynomial-time verifiers for polynomial-length binary words $R$ and $C$ with the following properties.
\begin{enumerate}
\item An accepted source word $R$ reports a positive integer $m(R)$ dividing $h_X$. There exists exactly one accepted $R_X$ with $m(R_X)=h_X$.
\item For any accepted $R$, acceptance of $C$ for $(X,Y,\delta,R)$ implies $\mathcal I(X,Y;\delta)\ne\varnothing$.
\item For $R=R_X$ the number of accepted comparison words equals the indicator of $\mathcal I(X,Y;\delta)\ne\varnothing$.
\end{enumerate}
The word $R_X$ is shared by all targets of the same format with the same exponent matrix. The prime factorization of $m(R)$ can be included.
\end{theorem}

The assertion about false comparisons holds for \emph{every} accepted source word. The uniqueness assertion is needed only at $h_X$. An equivalent pair can have many certificates of lower order.

\begin{definition}\label{defM}
Use $M$ as local notation for the following condition on a language. A polynomial-time relation on polynomial-width words has no witnesses on a negative input. On a positive input it has a unique word maximizing an integer score computed in polynomial time and lying in $\{0,\ldots,b(N)\}$ for a fixed polynomial $b$ in input length $N$. For $M_{\rm tot}$ there is a unique maximizing word on every input and a polynomial-time output test on it gives the decision. We use the same total formulation for output functions.
\end{definition}

Set $L=\lfloor\log_2|A|\rfloor$. Its value is polynomially bounded since $|A|\le q^{\sum_i n_i^2}$. Score $(R,C)$ by $\lfloor\log_2 m(R)\rfloor$. Every proper positive divisor of $h_X$ is at most $h_X/2$. Thus Theorem~\ref{root} implies membership in $M$. Distinguishing the value bound from a bit-length bound is essential in the following consequences.

\begin{corollary}\label{early}
Ordinary and special-linear finite-field tensor isomorphism have smart polynomial-time reductions to Unique-SAT using at most $L+1$ queries, at most one answered affirmatively. Both decisions belong to $\UAP$, unambiguous alternating polynomial time. For smooth geometrically connected source stabilizers the positive decision has a $\UP$ verifier on the promise, without additional order information.
\end{corollary}

Here a smart reduction submits only formulas with at most one satisfying assignment along the actual computation. The game condition for $\UAP$ requires uniqueness at \emph{all} winning positions, including ones reached after mistakes. We prove these statements in Sections~\ref{Consequences} and~\ref{geo}. None of the unrestricted statements supplies a $\UP$ certificate that a record has the largest possible score.

\subsection{Relation to earlier work}
Valiant's unambiguous model~\cite{ValiantUP} constrains the actual number of successful computations. Signed counting permits cancellation~\cite{FFK}. For graph isomorphism, the counting bounds of K\"obler, Sch\"oning and Tor\'an~\cite{KST} and Arvind and Kurur~\cite{AK} illustrate how to extract information from symmetry without computing a canonical labeling. Niedermeier and Rossmanith~\cite{NR} studied unambiguous alternation. Crasmaru, Gla{\ss}er, Regan and Sengupta~\cite[Theorem 2 and Corollary 3]{CGRS} proved the corresponding smart reduction and unambiguous alternation results for graph isomorphism. We use their global definition and their closure theorem.

It is useful to locate the present question relative to polynomial tournament and Condorcet winner classes. Gilboa, Goldberg, Koutsoupias and Nisan~\cite[Theorems 4.1 and 4.2]{GGKN} show that $\mathsf P^{\mathsf{NP}}\subseteq\mathsf{PCW}\subseteq\mathsf{PTW}$. Thus even direct verification of matrices already puts tensor isomorphism in both classes, and the same holds for graph isomorphism. For the decision version of $M_{\rm tot}$, binary search by ordinary $\mathsf{NP}$ queries for a score at least a given threshold, followed by a query about the output at the optimum, uses $O(\log N)$ questions. Such threshold questions may have many witnesses. Our interest is in polynomially many questions for which each queried formula along the computation has at most one satisfying assignment. This relies on a unique word at the optimum and a polynomial bound on the number of levels.

Grochow and Qiao~\cite{GQ,GQ4} developed the reduction theory for tensor isomorphism, including applications to groups and algebras. See also Chen et al.~\cite{CGQTZ} for actions by classical groups and Grochow et al.~\cite{GQ5} for the change of ground ring. Here the classical groups of growing rank enter inside the unknown stabilizer even when the acting group is the full product of general linear groups. A reduction of decision problems need not preserve stabilizer orders or identify unique witnesses. The distinction between counting maps and counting orbits also enters the work of Pak and Zhang~\cite{PakZhang}.

Two immediate predecessors are the signed tensor comparison construction~\cite{Signed} and the power-of-two acceptance construction~\cite{PW}, hereafter PW. Power-of-two acceptance in the sense of~\cite{BHR} allows exponentially many accepting words. The structural statement of PW, Proposition 10.1, gives a highest level of \emph{signed} mass one. Two positive words and one negative word already demonstrate the obstruction to using this conclusion as a Unique-SAT instance. We use specific earlier procedures, especially PW, Propositions 7.1, 8.1 and 14.1. We give their precise roles and explain which properties of their proofs are needed. The signs from PW, Sections 15 and 16.2, play no role here.

\subsection{The two selection problems}
First suppose the components of a candidate subgroup are known. For a small prime group $Q$ one can select an element of a right multiplication orbit. Applying several such rules to the same matrix leaves a compatibility question. Instead we let the matrix act by conjugation on the individual algebras $k[Q]$. Multiplying by a commuting component has no effect there. The remaining freedom from each $Q$ is now its center. The different centers are absorbed in a single commutative section of the space of maps.

The second problem concerns the components themselves. An embedding of a quasisimple group can be specified by images of a fixed generating list. Even when its matrix image is fixed, the list of images varies under automorphisms of a simple quotient. A list modulo inner automorphisms is short. A single inner orbit can be very large. We choose representatives by two methods.
\begin{itemize}
\item In bounded rank, verified root polynomials give an algebraic action free on geometric points with a bounded number of parameters. We choose a geometric orbit point, then descend to the finite group by solving an equation of Lang type. The transition element determines every choice used in descent.
\item In growing classical rank, a nonzero differential recovers an ordered family of natural endomorphisms or a twisted vector basis. Splitting a matrix algebra in invariant coordinates and then correcting the form gives a projective basis. The differential can have a noncentral kernel in characteristic two. We handle that case separately.
\end{itemize}
The two selections make an intrinsic record attainable. To force it at full order we use normal prime subgroups of pointwise stabilizers on a polynomial set of labels. The kernel argument proving that the permutation test suffices is in Section~\ref{FullOrder:3}.

\subsection{Organization and dependencies}
Section~\ref{tools} sets out the local verification tools. Sections~\ref{Maximum} and~\ref{FullOrder} prove Theorem~\ref{root} using the frame result of Section~\ref{Frames}. Section~\ref{digits} explains the representation input, including uniqueness on repeated constituents. The fixed-dimensional elimination argument in Section~\ref{Frames:2} uses only field arithmetic. It is available to both descent arguments, so their use in frame selection introduces no circular dependence. Sections~\ref{Lang} and~\ref{Special} treat ordinary and exceptional Frobenius maps. Section~\ref{Classical} supplies the growing-rank construction. The final sections derive the complexity and geometric consequences.

\begingroup
\small
\tableofcontents
\endgroup

\section{Local computations and their certificates}\label{tools}

The large groups that appear below have quite different input representations. We give the conventions and the local results we invoke from PW. Each subroutine has a specified domain. A failed membership test with a legitimate input can be a perfectly good output. If an operation only has a unique transcript on affirmative instances, we use it only when success is required. In particular, we never infer a negative membership test from failure to produce an affirmative transcript.

\subsection{Encodings, permutations and fields}
An unambiguous computation of a function on a domain means a polynomial-time deterministic predicate on the input and a polynomial-width transcript, with exactly one passing transcript on each input of the domain. The value is read from the transcript and the input. Whenever we compose these computations, store the answers, subtranscripts and all list lengths at specified positions. Unused space is checked to be zero. Reject a failed test, an out-of-range index, overflow of a declared bound, or a running time exceeding the polynomial clock. The least index in a list of successfully computed values can be selected deterministically. Selecting the first of a list of existential guesses would require a separate argument.

A finite sequence of these procedures needs a global polynomial bound on the transcript. For a polynomial number of calls with polynomially bounded inputs and a common polynomial bound per call, this follows by multiplication. Uniqueness follows by the first place at which two purported transcripts differ. A variable number of nested field extensions needs more care. We address that issue explicitly in Lemma~\ref{elim2}.

We use the deterministic permutation algorithms for orbit computation, membership, order, point stabilizers and generator reduction~\cite{FHL,Seress}. Here is our convention for a canonical table. Order the points. At the stabilizer of the first $i-1$ points, record for every possible image of point $i$ the least permutation with that image, in lexicographic order of its image list. Include one specified empty symbol for unattainable images. After a feasible initial segment of images, all solutions are a coset of a pointwise stabilizer. The next possible images form an orbit transported by any representative of the coset. Choose the least image and update the representative. This proves the polynomial bound for constructing the table and its independence of the given generators. It generates the group by stripping off one image at a time. To verify a guessed table, generate the group from its entries and recompute the table. A subgroup transporter $gB$ has a unique least element by the same procedure. See also Hulpke and Linton~\cite{Hulpke} for ordering subgroups and cosets.

We use a variant for lists of distinct objects. A permutation group on the positions can reorder the list. At the first position minimize the actual entry, then restrict the reordering to those attaining it, and continue. Distinctness identifies the original position uniquely whenever its value is specified. This makes each surviving set a coset of a pointwise stabilizer. Distinctness will follow from the labels and their tags. This argument would not suffice for arbitrary repeated entries.

Integer factorizations of positive integers of polynomial bit length have a unique transcript by sorting the primes, testing primality~\cite{AKS} and checking the product. For polynomials over finite fields use monic irreducible factors and a separate leading coefficient, with a distinguished encoding for the zero polynomial. Frobenius powering modulo a proposed factor and the subfield criterion test irreducibility~\cite{LN}. These are verification assertions.

In all calls requiring a common field, arithmetic uses polynomial bases or towers with fixed ordered bases. For divisibility-compatible field models we use PW, Section 6.2. We recall the essential convention. Build nested fields of each prime-power degree up to a common polynomial bound, then combine coprime degrees by tensor products over the prime field. To obtain the prime-power chain one may construct its largest member by the extension procedure in Section~\ref{Lang}, then take successive fixed spaces of Frobenius. For a smaller degree in this chain the inclusion is the actual subfield map. For composite degrees the inclusions are tensor products with units on missing factors. We use the same models during a selection and throughout the entire orbit under consideration. Comparisons of two fields use only their least common multiple degree. To identify a presented field with a model, factor its defining polynomial there and take the first root in the fixed coordinate order, requiring the already chosen restriction on any prescribed subfield. The possible identifications form a Frobenius orbit. Bases and inclusions can be compared by linear equations. One need not form the composite of all fields in a polynomial list.

\subsection{Commutative sections on flags}
The following is the precise counting operation used in our lift tests. Fix flags on every source and target space with matching dimensions. Use an echelon convention to split each flag into grades, by successive independent extensions. Write $U$ for the flag kernel acting trivially on the source grades. The group of block diagonal transformations on the grades is identified with its subgroup in the splitting. Take a unital commutative reduced $k$-algebra $A_0$ of grade-preserving block matrices and an invertible graded map $r$ to the target.

\begin{prop}[PW, Proposition 7.1]\label{flags}
The number of elements of $r A_0^\times$ which lift to members of $\mathcal I(X,Y;\delta)$ respecting the flags has an unambiguous computation. A lift of a given feasible graded map can be computed by fixed choices. The order of $H_X\cap U$ is also available. Invariance of the flags under $H_X$ is unnecessary.
\end{prop}

We give the details explaining why this procedure also certifies a correct negative count on proposed flags. Let $S,T$ be the splitting matrices. With $x=S^{-1}X$ and $y=r^{-1}T^{-1}Y$, in the tensor action, one seeks
\[
   utx=y,\qquad u\in U,\quad t\in A_0^\times,\qquad
   \chi_j(t)=\delta_j/\chi_j(TrS^{-1}).
\]
Indeed the lift is $TrutS^{-1}$. Dropping the basis determinants can change this problem even for two complete flags of a plane. Choose source and target bases interchanged by a transposition, with $r=1$. Over an odd field the multiplier in a determinant-one comparison must have determinant $-1$.

Use levels on the tables by adding the levels on their slots, increasing in the direction of the strictly triangular action, reversing the direction on dual slots. Then $u-1$ raises level. The range is bounded by the sum, with repetitions, of the dimensions in a table. In the group fixing $x$ below level $i$ the map $u\mapsto (ux-x)_i$ is additive by the level rule. Its image $D_x$ is a prime-field subspace. The successive superdiagonals in $U$, refined by single prime-field coordinates, give a generating sequence with unique product exponents in $\{0,\ldots,p-1\}$. For a scalar additive test, use the last generator with nonzero image to clear earlier images and remove that generator. The new leading positions are unchanged for the survivors. Their ordered products are distinct and lie in the kernel, and counting shows that they exhaust it. Iterating computes each displacement space, lifts and the residual kernel order. The binary size of $p$ suffices.

The induction for all parameters at once maintains corrected tables for which the successful earlier parameters $C$ are exactly the $t$ matching all earlier levels with no further triangular correction. Initially $C$ is the determinant locus. A nonempty $C$ is a coset $t_0 B$ cut out by monomial equations. For every $t\in C$ one has $tD_x=D_y$, since earlier levels agree and the diagonal transformations normalize $U$. The current condition is $y_i-tx_i\in D_y$. Average a prime-linear projection onto $D_x$ over $B$ to obtain a $B$-invariant projection $P_x$, and use $P_y=t_0P_xt_0^{-1}$. Averaging is legitimate since $A_0^\times$ has order prime to $p$. Triangular changes on the two sides remove $P_xx_i$ and $P_yy_i$, so matching at level $i$ becomes exactly the current condition. These changes preserve liftability at every higher level by normalization of $U$.

The averaging step does not need generators of $B$ or a choice of $t_0$. Write $A_0$ as a product of fields. Its primitive idempotents can be certified by a complete orthogonal decomposition with each corner a field. A field corner can be checked by the dimension one of its $q$-power fixed space over $k$ after checking reducedness. Sort the idempotents. On the tensor space, distribute over field summands and split tensor products over $k$ into fields. The dimensions add up to the dense dimension. Dual field coordinates are given by trace duality. On the space of prime-linear maps between two field summands $E,F$ use
\[
  F\otimes_{\mathbb F_p}E\simeq\operatorname{Hom}_{\mathbb F_p}(E,F),
  \qquad a\otimes b\longmapsto \bigl(z\mapsto a\,\operatorname{Tr}_{E/\mathbb F_p}(bz)\bigr).
\]
The weight of conjugation is the target multiplier times the inverse source multiplier in the corresponding embeddings. The average keeps the weights constant on $C$, and their constant values give the additional multipliers for $P_y$. Matching the corrected tables again gives monomial equations. This explains why working only with $k$-linear maps would lose information.

For precision, the scalar operation invoked here is PW, Lemma 6.1. Split the multiplicative orders of all fields into primary parts, using the verified factorizations. At one prime $\ell$ take a field where the largest $\ell$-part $M$ occurs. The root groups of smaller orders $m$ embed compatibly in that cyclic group through the intersection fields, by the gcd identity for $p^a-1$ and $p^b-1$. Carry each actual Frobenius twist into its exponent. Replace a variable of order dividing $m$ by the $(M/m)$-th power of a variable in $\mu_M$. This has constant fiber $M/m$. Over $\mathbb Z/M$ perform invertible row and column operations on exponents, choosing pivots of least valuation. Apply the row operations multiplicatively to right sides. A nonzero diagonal pivot $\ell^i$ requires right side in the subgroup of order $M/\ell^i$ and contributes $\ell^i$ solutions. A free variable contributes $M$. Divide the count by the substitution fiber sizes. A further weight is constant on a nonempty coset precisely when its transformed exponents vanish at free positions and are divisible by the corresponding pivots elsewhere. Express it by the pivot rows to evaluate it. This supplies all the scalar tests, including inhomogeneous rows. A determinant is a product of field norms raised to their multiplicities, so its row is also of this kind. This reconstruction of the section procedure uses no discrete logarithm choices.

\subsection{Prime subgroups and centers}
We use PW, Proposition 8.1, on each group of order a power of $\ell$, where $\ell=p$ or $\ell$ is polynomially bounded. It supplies a unique verified code with a generating list, an order and membership tests, and a unique selection in each right multiplication orbit $gQ$. Such a selection means that a candidate in the orbit can be tested for being the distinguished element of that orbit, without presenting any second element. We recall the mechanisms governing uniqueness. For related work on solvable matrix groups see Luks~\cite{LuksSolv}.

In the overgroup used in the code one has a chain of successive cyclic factors of order $\ell$, with specified lifts and readable digits. At a nonzero subgroup image take a generator with leading digit one, clearing every later occupied digit by multiplication on the right. Two results differing for the first time in a vacant digit would have a quotient whose leading position is vacant, which is impossible. Verify closure by sifting generator powers and pairwise commutators. Descending on the pivots, the subgroup generated at later positions is normalized by the new generator, whose image has order $\ell$ there. This proves the order formula and membership test. It also proves that on a given right orbit, clearing the occupied positions after reducing modulo the overgroup has one possible result.

For the defining prime the overgroup is unitriangular on the successive full fixed spaces on quotients. For other primes the construction uses cyclic permutations of children of nodes and primary scalars on leaf bases. In particular it does not require a permutation representation on the vectors of the input. We recall two points about PW, Sections 8.3--8.5. After adjoining the primary roots needed for eigenvalues, split each block into isotypic components. On an isotypic component of simple dimension greater than one, a central element of order $\ell$ in the projective image lifts to an operator with scalar $\ell$-th power. Its conjugation character is nontrivial by Schur's lemma. Its $\ell$ eigenspaces are cycled transitively. The needed eigenlines in the span algebra are intrinsic, each having dimension one by the intertwining lemma on the simple constituent. The list is obtained by successive intersections with eigenspaces of generator conjugations. Retained spaces at each stage form a direct sum. Choosing the first eligible line and transporting the whole cyclic split to translates therefore needs only polynomially many subspaces.

At a leaf the remaining stabilizer acts by a common scalar also in the presence of multiplicities. Transport one basis and divide its entire tuple by the primary part of its first nonzero entry. Transport ambiguities disappear. The proposed tree is recomputed after checking the subgroup in its digit overgroup. Thus the overgroup is prescribed by the subgroup. These details explain why the orbit rule can be applied to conjugation matrices of different groups independently. The same splitting argument shows that a nondefining prime group acting faithfully in dimension less than $\ell$ is abelian, since every absolute simple constituent then has dimension one.

We also use the center and relative centralizer procedures of PW, Section 11.2. For clarity let $N$ be normal in a coded group $Q$ for a small nondefining prime $\ell$. To impose $[x,T]\le N$ on $x$ in a specified subgroup, for $T\le Q$, take $D_0=Q$ and
\[
                 D_{i+1}=N D_i^\ell[Q,D_i].
\]
Modulo $N$ this descends to one, by comparison with a central series of prime-order factors. On elements satisfying $[x,T]\le D_i$, the list of commutators with generators of $T$ modulo $D_{i+1}$ is an additive homomorphism. Take its kernel by prime-field elimination, including generator powers and commutators together with the words for a basis of relations. Generation follows by passing to the elementary abelian quotient. Each normal closure is computed by adding conjugates and compressing using the pivot test. Every strict enlargement at least doubles order. This gives the required polynomial bounds.

Starting at $C=Z(Q)$ enlarge it while $C_Q(C)>Z(C)$ by adjoining
\[
                \{x\in C_Q(C):[x,Q]\le Z(C)\}.
\]
The enlarged subgroup contains $C$, its center contains the old center, and the property $[Q,C]\le Z(C)$ persists. Strictness follows by intersecting the nontrivial normal subgroup $C_Q(C)/Z(C)$ with the center of $Q/Z(C)$. All steps are characteristic. Thus we reach the subgroup needed for the labels of Section~\ref{Maximum:3}.

\subsection{Two tests of uniqueness for subspaces}
First, for a proposed algebra $A_0$ and a set of primes, let $D$ be the corresponding Hall part of the intersection of its unit group with the graded stabilizer. Testing $k[D]=A_0$ amounts to checking that the specified part of the intersection order drops in every maximal proper unital subalgebra. Indeed that intersection is abelian. A proper subalgebra in a product of fields either restricts a coordinate to a proper subfield or identifies two isomorphic coordinates by a field isomorphism. To see this, decompose the subalgebra itself as a product of fields. Each surjective coordinate comes from exactly one field factor, and if all are surjective with distinct factors the whole product is obtained. Maximal subfields and identifications are listed by Frobenius. Thus the section test suffices, with a polynomial number of calls.

Second, the Jacobson radical of a finite-dimensional algebra $R$ over $k$ has a unique echelon description. Check that a proposal is a nilpotent two-sided ideal with semisimple quotient $B$. For semisimplicity solve the linear equations on a tensor $\sum_i x_i\otimes y_i$ in $B\otimes_k B$ given by
\[
     \sum_i x_i y_i=1,\qquad
     \sum_i a x_i\otimes y_i=\sum_i x_i\otimes y_i a\quad(a\in B).
\]
This tensor averages a projection onto any submodule to a module projection. Conversely a semisimple algebra over a finite field splits into matrix algebras over the closure by the structure theorem and separability~\cite{CR}. On each matrix factor use $\sum_i e_{i1}\otimes e_{1i}$, adding over the factors. Solvability descends by equality of linear ranks. No division by a matrix size is needed. This also gives the verification of the semisimplicity hypothesis in Section~\ref{digits}.

\section{From subgroup data to ordinary witnesses}\label{Maximum}

We construct the source record and its comparison test. Write $p$ for the characteristic, $k$ for the input field, $H$ for the homogeneous stabilizer, and $n$ for the sum of dimensions of the named spaces. We assume $n>0$. A system with no spaces needs only equality of scalar data and the determinant equations on the identity. The construction has two parts. First we show divisibility on every successful record and analyze the intrinsic choices. Then we show in Section~\ref{FullOrder} that equality of orders forces every one of those choices.

\subsection{Inputs from the signed construction}\label{Maximum:1}

We use the local procedures of PW~\cite{PW}. Its Proposition 10.1 has signed mass one at the highest source score. We replace both uses of cancellation in the structural record. The algebra of a single prime action will be as important as the group acting on it.

Use a fixed order on all lists, row echelon coordinates for subspaces and one encoding for each padded word. A procedure with one correct polynomial-time transcript, all others rejected, can be used inside an ordinary witness by including its entire transcript. When a subroutine has this property only on its indicated domain, reject failed checks and enforce polynomial clocks everywhere. For arbitrary proposals we specify which checks must be sound before any optimization.

Here are the inputs with their roles. Put $p=\operatorname{char} k$, let $n$ be the total dimension, and let $H$ be the homogeneous stabilizer.

\begin{itemize}
\item PW, Sections 6--8~\cite{PW} supply finite-field arithmetic, flag sections and prime-subgroup codes. For fixed source and target flags write $U$ for the strict triangular kernel, $\pi$ for the graded map on the source flag stabilizer $B$, and $G_0=\pi(H\cap B)$. Compute $|H\cap U|$, test membership in $G_0$, and for a commutative reduced unital graded algebra $A$ count the graded maps in $rA^\times$ admitting a comparison lift. The last test uses the original frame determinants, even for distinct flags. In particular it tests existence without guessing a multiplier. Use PW Proposition 8.1 for one subgroup code with generators for each $p$-subgroup and for each $\ell$-subgroup with $\ell\le n$. It also selects one matrix in a right multiplication orbit of such a coded group. Trivial direct summands can be used to meet a dimension bound.
\item PW, Sections 10--12~\cite{PW} give the flags, nilpotent subgroup data, labels and short-class component tests described below. In particular there are polynomial-size intrinsic short lists covering the sporadic and alternating factors, all factors of Lie type in other characteristics and bounded exceptions. The construction uses the classification of finite simple groups. We include the tests relevant to uniqueness below.
\item PW, Sections 13--14~\cite{PW} give the remaining models, coordinates, lifts of automorphisms and the unique verification of a \emph{specified} frame. Our frame selection theorem of Section~\ref{Frames} is the extra input for large components of Lie type in defining characteristic. It chooses one frame per embedded component and model. We use neither the signed decorations of PW Section 15 nor the signed generator test of PW Section 16.2.
\end{itemize}

For the solvable case prohibit all components. The empty component product will be the intrinsic one. Apart from the elementary permutation algorithms, the solvable proof needs only the flag and prime procedures and the nilpotent labels. In particular, the promise is on the source and requires no bound on derived length or on any Sylow order.

\subsection{Intrinsic data and candidate data}\label{Maximum:2}

For clarity, the group-theoretic target, in the terminology of~\cite{Isaacs}, is
\begin{equation*}
P_* = O_p(H),\quad G=H/P_*,\quad F=F(G),\qquad T=C_G(F)/Z(F).
\end{equation*}
Here $O_\ell$ is the largest normal $\ell$-subgroup and the Fitting subgroup is the product of these commuting normal prime subgroups. We have $O_p(G)=1$. The Fitting subgroup of $T$ is trivial, since its preimage would be nilpotent by central extension and normal in $G$, hence inside $F\cap C_G(F)$. The socle of $T$ is therefore a product of nonabelian simple groups with trivial centralizer. Indeed a nontrivial normal centralizer would contain a minimal normal subgroup of $T$ centralizing itself. Let $K_*$ be the product of the derived groups of the preimages of the individual simple factors in $C_G(F)$. These are perfect, pairwise commuting, and quasisimple. Each preimage is its derived subgroup times the central kernel, and residual cross commutators into the center vanish by perfectness. In particular
\begin{equation*}
C_G(F)\cap C_G(K_*)=Z(F).
\end{equation*}
For solvable $H$ the socle in question is trivial.

Use the following candidates, with the verification order of PW Section 17.1.

\begin{enumerate}
\item A coded $p$-subgroup $P\le H$ gives the coarse flags of successive fixed spaces on quotients. Guess refinements on the coarse grades and use the resulting fine flags for $B,U,\pi$. Require $H\cap U=P$ by containment and order. Consequently $G_0$ has a well-defined action on the coarse grades by lifting. On every coarse grade verify the refinement is exactly the filtration by powers of the radical of the algebra spanned there by the proposed component product $K$, using its lifted generators. This last check is done after the components have been checked on the fine grades. It is unique for fixed coarse data and $K$. At $P_*,K_*$ these flags are invariant and the action of $G$ on fine grades is faithful, since its possible extra kernel is a normal $p$-subgroup. The refinement makes the fine grades semisimple on the components.
\item Take coded commuting $Q_\ell\le G_0$ for the nondefining primes $\ell\le n$, including trivial slots. Put $Y=\prod_\ell Q_\ell$. Use the algebra $A_0$ of PW Section 11.1, commutative reduced and unital, centralizing $Y$. Let $D$ be the part of $G_0\cap A_0^\times$ supported on primes greater than $n$. Require $A_0=k[D]$. This is verified by comparing large parts of section orders on maximal subalgebras as in PW Section 9. No generator of a large cyclic group is guessed. At the intrinsic data the small parts and large part of $F$ give these groups. Large prime groups are abelian by the matrix degree bound of PW Section 9 and are semisimple since $O_p(G)=1$.
\item Take pairwise commuting quasisimple components in $G_0$ with product $K$ centralizing $Y,A_0$ and $Z(K)\le YD$. As in PW Section 11.1, split center generators into prime parts, testing the small parts in the codes and the large parts in $A_0^\times$ and requiring the defining part trivial. Thus $K\cap YD=Z(K)$ and $K/Z(K)$ is the product of the simple quotients. The number of components is bounded by the ambient log order.
\item For a short component use the prescribed automorphism-invariant list $X$ described in Section~\ref{FullOrder}. Store the sorted set of commutators of lifts of pairs from $X$ and the list $X$ in the resulting permutation representation. Verify the quotient and the list by the marked test there. Central lift choices disappear from commutators. Both the representation of the quotient and the list are forced.
\item For a framed component take the specified model of Section~\ref{FullOrder}, require the generator images to pass PW Proposition 14.1, and require the canonical frame of Section~\ref{Frames} for that model and image. Use separate tags for the two kinds. In the solvable variant prohibit both kinds.
\end{enumerate}

\paragraph{Order of verification.}
For a proposed flag pair the flag procedures work before we have identified any intrinsic subgroup. Test $P\le H\cap U$ and equality of orders first. This licenses coarse actions, since the coarse flags are those of $P$ and $P$ acts trivially on each coarse grade. For example, to lift a specified fine matrix in $G_0$ use the flag procedure with scalar algebra $k$ and the specified multiplier one, or its fixed-matrix lifting test in PW, Section 7. Distinct lifts differ by $P$ and give the same coarse matrix. Only the induced matrix is needed, so use the prescribed lift computation, without leaving a free choice in the record.

Check the prime groups, the algebra and the proposed component generators on the fine grades. In particular the separability equations in PW, Proposition 14.1 test semisimplicity of the span of the proposed frame matrices. They do not appeal to correctness of the guessed refinement. Run the frame selection only on a verified tuple. Test commutation and central membership, and use lifts of the verified generators for the radical filtration on the coarse grades. Reject unless the resulting fine flags are the guessed ones. This order avoids using a structural theorem about intrinsic subgroups to verify that the proposed matrices have the required form. Finally compute labels, the subgroup permutation tests and the representative tests. Unused slots and all auxiliary words have prescribed padding.

\subsection{Labels and inner actions}\label{Maximum:3}

Let $N\le G_0$ normalize the candidate data as in PW Section 16. Precisely, impose normalization of each $Q_\ell$ and $A_0$ and transport of the component collection, respecting kinds, short lists and model names. A normalizer need not carry a preferred frame to a preferred frame. We take these disjointly tagged labels.

\begin{itemize}
\item Use the embeddings of $A_0$ and the Fitting labels of PW Section 11.3. For each $Q=Q_\ell$ the latter use a characteristic subgroup $C$ with $[Q,C]\le Z(C)$ and $C_Q(C)=Z(C)$, obtained by successive centralizer enlargements. Put $R=k[C]$. Label the embeddings of $Z(R)$ and the subspaces $eZ(R)x$ tagged by their primitive central idempotents $e$, for $x\in C$. By the character argument there, their number is polynomial.
\item For each short component label its individual commutator generators tagged by the component. Carry along the class list as part of the component data.
\item For each framed component use \emph{all} the frames modulo precomposition by inner automorphisms. Each label can be written as the unique actual generator tuple chosen for that inner orbit by Section~\ref{Frames}. There are as many labels as outer automorphisms. Under transport conjugate the tuple and then take its representative again.
\end{itemize}

Use one ordering per record, with embedding models on the source supplied by the arithmetic in PW Section 6. Transport an algebra embedding by precomposing with inverse conjugation, retaining the codomain. Matrix subspaces, embedded subgroups used as tags and tuples are encoded in fixed coordinates. For a component tag first compute the sorted set of its untagged commutator generators or inner-orbit representatives, as appropriate. Then pair each entry with that set and the model name. This does not recurse. An untagged set determines its generated subgroup and hence distinguishes different components. Proposals list each actual component once, in the induced order. When transporting the tag, transport and sort its entire underlying set afresh. All labels are intrinsic under transport, although the representatives of frame orbits must be recomputed after conjugation. They are distinct within their types. Use the action $\rho$ on these labels and put
\begin{equation*}
\Lambda=\rho(KY).
\end{equation*}
Compute $\Lambda$ by its generators. We do \emph{not} assume $Y$ fixes the labels. The group $D$ does fix every label. At the intrinsic data using prescribed short lists and models, $N=G$ and
\begin{equation}
\rho^{-1}(\Lambda)=K_*F.
\label{eq:Maximum1}
\end{equation}
We give the kernel argument of PW~\cite[Section 16]{PW} in the present notation. Correct a label permutation in $\Lambda$ by $K_*Y$. A pointwise fixer centralizes the short components. It acts by an inner automorphism on each framed simple quotient and therefore on the component itself, since an automorphism of a perfect group trivial on the central quotient differs from the identity by a homomorphism to the center. Remove those inner actions using elements of the framed components, which fix all labels. The residual normal subgroup $\ker\rho\cap C_G(K_*)$ acts on $F$ through a nilpotent group fixing $Z(F)$ pointwise. Indeed its action fixes $D$ by the embedding labels, and on each $Q$ it acts through an $\ell$-group. Fixing the line labels and field embeddings sends each $x\in C$ to $x$ times a member of $Z(C)$ and fixes $Z(C)$ pointwise. The differences inject the induced action on $C$ into a product of copies of $Z(C)$. For elements fixing $C$ pointwise, the differences on $Q$ centralize $C$, giving the same argument since $C_Q(C)=Z(C)$. Also $Z(Q)\le Z(C)$. The kernel on $F$ is contained in $Z(F)$ by Section~\ref{Maximum:2}. Thus the residual subgroup is nilpotent by central extension, and lies in $F$. The converse inclusion in \eqref{eq:Maximum1} follows from $F=YD$.

\subsection{Selecting exactly one representative}\label{Maximum:4}

Enlarge the algebra used in a graded section to
\begin{equation*}
A=k[A_0,Z(Y)].
\end{equation*}
This is a commutative reduced algebra. The indicated generators commute and are semisimple, so this follows by simultaneous diagonalization. Centers of the coded prime groups are available by the central series calculations in PW Section 11.2. The algebra centralizes $Y,K$ and is normalized by $N$. At the intrinsic data
\begin{equation}
A=k[Z(F)],\qquad G\cap A^\times=Z(F).
\label{eq:Maximum2}
\end{equation}
Indeed the intersection is abelian and normal, hence in $F$, and it centralizes $F$. The order test in Section~\ref{Maximum:2} still uses $A_0$.

Use as certificate an echelon subspace $rA$ of graded maps to the target, requiring an invertible representative $r$, equality with the proposed space and a successful flag section in $rA^\times$. To extract $r$, in each summand given by right multiplication by a primitive idempotent of $A$, take the first nonzero echelon basis vector and add these vectors. This works on every genuine translate since each nonzero multiplier in a field factor is a unit there. The invertible members of the subspace are exactly $rA^\times$. All induce the same transported labels and the same conjugations on $Y,K$ and $A_0$.

\begin{lemma}\label{select}
Among the subspaces arising from a right multiplication orbit $gKYD$ of feasible graded maps at the intrinsic data, we can require exactly one subspace, with one successful transcript.
\end{lemma}

First normalize the conjugation on every component by right multiplication by that component. For a short component, require the ordered images of its distinct commutator generators to be lexicographically least under reordering by its inner permutation group. This uses the usual greedy permutation stabilizer chain on distinct entries. For a framed component require the conjugated source frame itself to be the selected representative of its inner orbit on the target. All inner actions are available and these corrections commute. This fixes conjugation on $K$, leaving freedom $Z(K)YD=YD$.

For each $Q=Q_\ell$ use the conjugation isomorphism
\begin{equation*}
r_*: k[Q]\longrightarrow r k[Q]r^{-1}
\end{equation*}
in the two echelon bases, a square invertible matrix. Its target space is constant throughout the orbit, since the other factors centralize $Q$ and $Q$ normalizes its own span. Right multiplication by $y\in Q$ changes the matrix by right multiplication by the matrix of conjugation by $y$ on $k[Q]$. This image is an $\ell$-group of order $|Q|/|Z(Q)|$. Certify its canonical code by containment of all generator images and equality of orders, then apply PW Proposition 8.1 to require the selected right representative. Pad by a trivial block if necessary. Every member of that right orbit arises from an allowed multiplication by $Q$.

The checks for different primes are independent because all the other prime groups centralize $k[Q]$. Two successful maps therefore differ on the right by $Z(Y)D$, contained in $A^\times$. This leaves exactly one subspace. The checks do not require representatives for the large primes. This proves the lemma. In contrast, applying separate prime tests to the same faithful matrix of the full action does not in general justify intersecting their selected sets. Passing to the individual conjugations and absorbing their common kernel into the section are both used here.

\subsection{Testing the permutation image}\label{Maximum:5}

Guess the canonical permutation table of a group $\Pi\ge\Lambda$ on the labels. For each canonical generator $\tau$ of $\Pi$ require a subspace certificate from Section~\ref{Maximum:4} with the source itself as target. Check that $r$ transports the candidate data as required for $N$, including the listed component tests, and that the induced permutation $\beta$ satisfies $\beta^{-1}\tau\in\Lambda$. The membership checks are those of PW Section 16.1. In detail, check the prime generators by sifting and $A_0$ by linear algebra. Check the short generator sets and lists by conjugation. For a framed component compare the canonical frame of the transported component with the indicated one, and compute the permutation of inner-orbit labels by the same operation. This tests equality of embedded groups as the tuples generate. Since $A^\times$ centralizes the relevant data, a successful flag section proves $\tau\in\rho(N)$ even on nonoptimal candidates. Also impose the selection lemma's checks. At the intrinsic data the choices before selection are precisely the subspaces of one $gK_*YD$ by \eqref{eq:Maximum1}. Thus each generator has one successful certificate. Membership of $\beta^{-1}\tau$ in $\Lambda$ uses the table, with no guessed correcting word.

As in PW Section 17, report
\begin{equation*}
m=|P|\,|Y|\,|D|\,|K/Z(K)|\,[\Pi:\Lambda].
\end{equation*}
The factor $|Y|\,|D|\,|K/Z(K)|$ equals $|KYD|$ since the intersection of $K$ with the nilpotent group is its center. It divides $|\rho^{-1}(\Lambda)|$ in $N$. Thus $m$ divides $|P||N|$, which divides $|H\cap B|$ and hence $|H|$. The intrinsic data attain equality by \eqref{eq:Maximum1}.

Call a record intrinsic when its groups, flags and component descriptions are the indicated intrinsic ones and $\Pi=\rho(G)$. At such data all remaining choices are forced. Indeed each generator has just one allowed subspace, and its checks have unique transcripts. We next establish the comparison property on this record. Section~\ref{FullOrder} supplies the additional tests that force intrinsic data whenever $m=|H|$.

\subsection{Comparison on the same record}\label{Maximum:6}

For a target guess the image flags as actual subspaces, then a subspace certificate from Section~\ref{Maximum:4} for a comparison. The flag section enforces the target and the original determinant equations. Thus a certificate implies equivalence even on a lower source record. For the intrinsic record all transporters induce the same image flags because $H$ preserves the source flags. In these coordinates the set of graded transporters is a single right multiplication orbit $gG$.

Transport the ordered tuple of source labels by $r$. Compute its least reordering under $\Pi$ by greedy permutation minimization on distinct entries. Require the tuple to differ from that minimum by reordering in $\Lambda$. In particular we allow the whole $\Lambda$-orbit of the minimum when imposing the checks of Section~\ref{Maximum:4}. The transported labels use the same codomains and intrinsic conventions throughout the orbit. For framed components check the transported generator tuple using its inner-orbit representative in the target coordinates, without guessing which target frame to use. Since conjugation carries the entire set of frame labels bijectively, these are distinct entries as required. The same assertions for embeddings and line labels follow by invertibility.

At the intrinsic record $\Pi=\rho(G)$. The least tuple is attainable and the displayed requirement cuts out exactly one right multiplication orbit under $\rho^{-1}(\Lambda)$ because the entries are distinct. By \eqref{eq:Maximum1} and the selection lemma precisely one subspace certificate remains. There is no independent guess of the reordering. This proves the asserted property of the attached certificate. With multiple targets the same source record serves all of them.

\section{A unique record at the full order}\label{FullOrder}

\begin{theorem}\label{main:FullOrder}
In the model of Section~\ref{Maximum} there is a polynomial-time verifier of source records with these properties.
\begin{enumerate}
\item Every record reports a positive divisor of the stabilizer order $h$.
\item Exactly one record reports $h$. In particular the integer $\lfloor\log_2 m\rfloor$ for reported order $m$ is a sufficient score. It ranges from zero through the floor of the log of the ambient order.
\item For that record there is exactly one attached comparison certificate for each equivalent target. No record admits such a certificate for an inequivalent target.
\end{enumerate}
\end{theorem}

In particular a correct claimed order now allows a single unique verification without knowing the other structural parameters. We use the construction, notation and external inputs of Section~\ref{Maximum}, including its frame theorem of Section~\ref{Frames}.

\subsection{Make the choice of component encoding intrinsic}\label{FullOrder:1}

Use one name per isomorphism type of nonabelian simple group, as in the classification. Use the standard identifications in Conway, Curtis, Norton, Parker and Wilson, \emph{Atlas of Finite Groups}~\cite{Atlas}, introductory material, and the simple group and automorphism theorems used in PW Sections 12--13~\cite{PW}. In particular use $C_r$ in place of $B_r$ in characteristic two, a single name in rank two for the common $B_2,C_2$ type, and the usual identifications in low ranks. Put sporadic types, the Tits group and the finite exceptional coincidences and multiplier exceptions on a fixed finite table. Give isomorphic types a single name also on this table. The $B_r,C_r$ families in odd characteristic and rank at least three must \emph{not} be identified by order.

Use frames for every remaining Lie type in the tensor characteristic. For each other type use a single prescribed nonempty automorphism-invariant set $X$ in the standard simple group $S$, omitting the identity. We explain explicitly why the short procedure can require this particular set, with a polynomial verification and one certificate for an embedded component.

\begin{itemize}
\item On fixed types use all nonidentity elements. On the remaining alternating groups use all three-cycles with their usual permutation model. Their automorphisms are induced by the symmetric group. There are polynomially many letters by the disjoint cycle subgroup bound of PW Section 12.
\item In Lie type over a different characteristic, the cross-characteristic estimates of~\cite{Landazuri} in the form used in PW, Section 12, give $Q^r\le (n+1)^{O(1)}$ up to an absolute constant, for field parameter $Q$ and rank $r$. Impose these polynomial bounds on submitted names, and check the characteristic and prime power. Use the whole nonidentity set for each exceptional Lie family and each classical family of absolute rank below six. In these bounded ranks the whole simple group has polynomial size. For classical families of absolute rank at least six take the automorphism orbit of the image of a fixed noncentral elementary addition in the special linear block from PW Section 12. For example use the first off-diagonal addition on a maximal totally singular coordinate space and its inverse transpose on the partner, or a single addition in linear type. In unitary type one uses the conjugate inverse transpose. These blocks occur in the derived classical groups, since the special linear block is perfect in the ranks used. The difference from identity on the natural space has rank at most two, so its conjugacy class has size $Q^{O(r)}$ by factoring such differences through a space of dimension two over at most the quadratic extension. Passing to the quotient does not increase this. The outer index is polynomial by PW Section 13.5. Thus the whole automorphism orbit has polynomial size.
\end{itemize}

For the last construction one can equivalently use the commutator of the additions on indices $(1,2)$ and $(2,3)$ in the indicated block. This gives the $(1,3)$ addition. Use the standard split or hyperbolic coordinates and fixed field bases. To spell out access to the element, in high classical ranks one may specify it by its projective matrix. The natural projective action on the simple quotient is faithful as in Section~\ref{Classical}, regardless of the characteristic of the tensor. Guess the unique simple group coordinates of PW Section 13 and check this projective matrix using the root word. For the whole nonidentity list use a traversal with the standard generators and discard the identity. On either list multiplication, equality and action by standard generators and outer representatives are available from PW Sections 13.2--13.5 in the \emph{model's} characteristic. Close the initial element under those permutations when using an orbit. All operations have fixed ordering and unique transcripts. These choices are part of the model, independent of the unknown identification with the embedded simple quotient. A polynomial cap on the list and on the work enforces the time bound on arbitrary strings.

Here are details of the central quotient calculation in PW, Section 12.1, in the case of our prescribed lists. Write $B'$ for the proposed sorted set of distinct commutator matrices, $J=\langle B'\rangle$. Test that each member is an invertible graded element of $G_0$ and permutes $B'$ by conjugation. The kernel of this permutation action on $J$ is $Z(J)$, since the matrices generate $J$. Write $\Sigma$ for the image. Deterministic sifting in $\Sigma$ provides a lift in $J$ for each permutation in the proposed list. Preserve products as straight-line expressions so no long words need to be expanded.

Represent $S$ on $X$ by conjugation. This is faithful since $X$ generates by simplicity. The permutations from the automorphisms on $X$ are equally faithful, and we have their generators. In the short test of Section~\ref{Maximum} use the proposed sorted commutator set and its permutation image $\Sigma$. Supply an isomorphism from the indicated model $S$ to $\Sigma$ by the ordered images of all members of $X$. Check generation and membership. On disjoint sets form the group generated by the pairs of corresponding elements and require its order to equal both group orders. Both projections are onto, hence isomorphisms, so this tests exactly a marked isomorphism. All groups in this test are permutation groups of polynomial degree.

Require the tuple of images in $\Sigma$ to be the least reordering under $\operatorname{Aut}(S)$ on $X$. Entries are distinct, so this uses polynomial-time permutation sifting and point stabilizers. The possible isomorphisms differ exactly by precomposition by these automorphisms. Require the commutator set to be exactly the one from these images by the lift and recomputation test of Section~\ref{Maximum}. Its intrinsic value is independent of the isomorphism by invariance of $X$ and independence of central lifts. Thus both the set and the isomorphism certificate are unique. The marking is used only for verification. When testing transport we use the sets and the component, without imposing preservation of the least marking. Any automorphism transports the prescribed sets. This prescription uses no order-dependent choice between two encodings.

To see why this also proves perfectness, equality to the recomputed commutator set implies $B'\subseteq [J,J]$. In the opposite direction the commutators in a genuine component generate it. Their subgroup is normal by invariance of $X$, and the quotient is abelian since lifts of $X$ together with the center generate. A perfect group has no nontrivial abelian quotient.

For clarity one can recover generators of the central kernel using only the same permutation chain. Fix transversals with identity at the base point, each lifted by one deterministic product. Use the transversals at each level and below as that level's generating set, with inverses. For each original matrix in $B'$ record the discrepancy between it and the product obtained by sifting its image. At each level also form the Schreier generators for the next stabilizer from these lifted transversals and generators. Sift their images through the remaining levels and record the corresponding discrepancies. All discrepancies are central. Modulo the subgroup they generate, any original word becomes a word in the lifted transversals. For a word in the kernel, Schreier rewriting then moves the word into the next level, because the lifted Schreier generators agree with their deeper products modulo the discrepancies. Continuing to the trivial final group proves that the discrepancies generate the entire kernel. The lists and their straight-line evaluations have polynomial size. There is no separate choice of central generators.

\subsection{What equality of orders forces}\label{FullOrder:2}

Retain all the containment and order checks of Section~\ref{Maximum}. Write $P,Y,D,K,\rho,\Pi,\Lambda$ as there. Consider \emph{any} record with $m=h$. The chain of divisibilities forces the flag stabilizer to contain $H$, the normalizer to be the entire graded group $G_0=H/P$, and
\begin{equation}
\Pi=\rho(G_0),\qquad \rho^{-1}(\Lambda)=KYD.
\label{eq:FullOrder1}
\end{equation}
Here $P$ is normal, $Y$ and $K$ are normal in $G_0$, and so is $D$, since it is defined by primes in the intersection with the normalized algebra. Write $F_0=YD$. We do not yet identify this group with the Fitting subgroup.

Every normal prime-power subgroup $R$ of $G_0$ centralizes $K$. Indeed $[R,K]\le R\cap K$ and the latter projects trivially into the product of nonabelian simple groups $K/Z(K)$ by normality. Thus $R$ acts trivially on that quotient and therefore on the perfect group $K$. Also
\begin{equation}
C_{G_0}(K)\cap KYD=YD
\label{eq:FullOrder2}
\end{equation}
by the center condition. We first recover the normal subgroups at the defining prime and at large primes.

Take first $R=O_p(G_0)$. It centralizes the normal $p'$-group $F_0$, hence fixes all labels including algebra embeddings. By \eqref{eq:FullOrder1} and \eqref{eq:FullOrder2} it lies in $F_0$ and is trivial. Thus $P=O_p(H)$ and $G_0=G$. For a prime $\ell>n$ different from $p$, take $R=O_\ell(G)$. This centralizes $Y$ and all parts of $D$ except possibly its $\ell$-part. That part lies in $R$, which is abelian by the large-prime degree bound of PW Section 9. Again $R$ fixes all labels, and \eqref{eq:FullOrder1}--\eqref{eq:FullOrder2} put it in $YD$. Thus $D$ already accounts for all large primes.

\subsection{A permutation test for each small normal prime subgroup}\label{FullOrder:3}

For each prime $\ell\le n$ different from $p$ let $W_\ell$ be the pointwise stabilizer in $\Pi$ of \emph{all labels except} those for $Q_\ell$. Even for a trivial slot keep the convention that the slots have separate types. The fixed set is invariant as a set, so $W_\ell$ is normal. Add the following verification to every record,
\begin{equation}
O_\ell(W_\ell)=\rho(Q_\ell).
\label{eq:FullOrder3}
\end{equation}
This is a polynomial-time test by Kantor and Luks~\cite[Sections 8--9]{KL} on permutation groups. No matrix group normal core computation is assumed.

We prove that on any full-order record \emph{before} this check,
\begin{equation}
O_\ell(W_\ell)=\rho(O_\ell(G)).
\label{eq:FullOrder4}
\end{equation}
One inclusion follows since $O_\ell(G)$ centralizes $K$, all other $Q_j$ and $D$. In particular it centralizes $A_0=k[D]$. Its image is normal in $\Pi$.

For the reverse inclusion put $W=O_\ell(W_\ell)$ and
\begin{equation*}
L=C_G(K)\cap \rho^{-1}(W).
\end{equation*}
This group is normal in $G$ since $W$ is characteristic in $W_\ell$. It maps onto $W$. Indeed any lift fixes the short generator labels and acts by inner automorphisms on the framed components. Remove those inner actions by their own component elements, which act trivially on every label. This uses precisely the inner-orbit labels of Section~\ref{Maximum}.

The kernel on $L$ lies in $YD$ by \eqref{eq:FullOrder1}--\eqref{eq:FullOrder2}. Let $S$ be a Sylow $\ell$-subgroup of $L$. Its image is all of $W$. It centralizes $D$ by the fixed embeddings. On every $Q_j$ for $j\ne\ell$, the pointwise fixer of its labels acts through a $j$-group by Section~\ref{Maximum:3}, so $S$ centralizes $Q_j$ as well. Inside the nilpotent kernel take its characteristic Hall $\ell'$-subgroup $J$. It is contained in the product of these other groups and $D$. Hence $L=JS$ by counting orders and $[J,S]=1$. It follows that $S$ is the unique Sylow $\ell$-subgroup of $L$, normal in $G$. This proves \eqref{eq:FullOrder4}.

Finally the kernel on $O_\ell(G)$ is contained in $Q_\ell$ by \eqref{eq:FullOrder1}--\eqref{eq:FullOrder2}. Therefore \eqref{eq:FullOrder3} holds exactly when $Q_\ell=O_\ell(G)$. All the new tests pass on the intrinsic record, and every full-order record passing them has $YD=F(G)$.

\subsection{No missing components}\label{FullOrder:4}

The image of $K$ in $T=C_G(F)/Z(F)$ is normal. Its kernel is $Z(K)$, since $K$ centralizes $F$ and $Z(K)\le F$. Its image is therefore a direct product of nonabelian simple groups. A normal subgroup of such a product is a product of factors, by taking commutators with the individual factors on which its projection is nontrivial. Thus each orbit of these factors under $T$ gives a minimal normal subgroup of $T$, and the image of $K$ is a product of some of the factors of the socle. If a factor is missing, take the derived group of its inverse image in $C_G(F)$. This perfect group projects onto the missing factor. It centralizes $K$ since the images commute and the cross commutators are central. Hence it fixes all labels. By \eqref{eq:FullOrder1}--\eqref{eq:FullOrder2} it lies in $YD=F$, a contradiction. Thus the socle is full, and taking the derived group of its preimage forces $K=K_*$. The individual components are similarly determined.

The refinements are now forced by the radical test on the coarse action. Section~\ref{FullOrder:1} fixes the component encodings, so the full record is unique by the selection lemma of Section~\ref{Maximum}. Existence follows by taking the intrinsic data with the prescribed component encodings. On other records we have only restricted the proposals for the order-divisibility proof. For the modified short lists that proof uses just generation, centrality of the lifting kernel and the tests of the lists and commutators. The comparison argument of Section~\ref{Maximum} is unchanged. This proves the theorem. \hfill$\square$

\noindent\textit{Consequence.}\enspace With an exact source order, even a source with arbitrarily large nonsolvable stabilizer has a total unambiguous source construction and an unambiguous positive comparison. In fact it suffices to know the integer part of its binary log, or any interval containing the order whose positive upper to lower ratio is strictly less than two. Require the reported divisor to lie in that interval. There is no assumption that the order can be obtained unambiguously on unrestricted inputs.

\section{The representation attached to a frame}\label{digits}
This section makes explicit the facts about specified frames that are needed for selection. There are two separate issues. Changing a quotient isomorphism must give the expected action on frames, even if the kernel of the covering map changes. Changing a frame must then have a predictable effect on the polynomial data used by the selector.

\subsection{Models and central quotients}
Fix a simple simply connected algebraic group $\mathbf G$ with split pinning over the algebraic closure of $\mathbb F_p$, and an endomorphism $F$ defining a finite group of Lie type in that characteristic. The field parameter of this group may differ from the size of the input field. Put $L=\mathbf G^F$, $S=L/Z(L)$. Use only the models assigned to frames in Section~\ref{FullOrder:1}. In particular $L$ is perfect and $S$ is simple. The classification and automorphism inputs are as in PW, Section 13.1, and Broto, M{\o}ller and Oliver~\cite[Theorem 3.4 and Propositions 3.5, 3.8]{BMO}. The centers and the finite exceptional cases can also be read from~\cite[Section 6.1]{GLS}. In these models $Z(L)$ consists of the fixed points of the geometric center. In particular it has order prime to $p$.

If $J$ is a quasisimple component whose center has order prime to $p$ and $J/Z(J)\simeq S$, every quotient isomorphism lifts uniquely to a surjection $L\to J$. Indeed the pullback is a central extension of $L$ by $Z(J)$ and splits by~\cite[Proposition 3.8]{BMO}. Two lifts differ by a homomorphism into the center, hence agree by perfectness. The image times the center is $J$, so the image contains $[J,J]=J$. The converse holds for a nontrivial homomorphism of $L$ to a matrix group with image $J$. The kernel projects either trivially or onto $S$. The latter would imply abelian image and hence triviality. An element central modulo the kernel is already central by the same perfectness argument. Consequently a frame, the tuple of images of a fixed generating list, specifies precisely one quotient isomorphism. Taking $J=L$ gives unique lifts of the automorphisms of $S$.

We recall the computational content of PW, Sections 13.2--13.5. Ordinary Frobenius maps have the form $F=\gamma\Fr_{p^f}$ with a pinned diagram permutation $\gamma$. For the special maps $F^2=\Fr_{p^{2a+1}}$. On simple root parameters the exponents are $p^{\kappa_\alpha}$, where $\kappa_\alpha=f$ in the ordinary case. In the special case the exponents have indices $a+1$ for short source roots and $a$ for long source roots. One uses the full field of the indicated split power of $F$. Its absolute degree and the rank are polynomially bounded in the ambient order bit length, by the finite group order formulas~\cite[Theorem 35]{Lectures}. Indeed the positive unipotent order alone grows at least exponentially in the rank and at least as a fixed positive power of the field parameter outside bounded cases. Check these bounds before expanding a proposed model.

Here and below word evaluation may use a sequence of products and inverses referring to earlier entries. The verifier works with the following data.
\begin{enumerate}
\item Fixed positive and negative unipotents generate $L$. Obtain generators in root coordinates by lifting bases of fixed vectors in additive layers, with the discrepancy at each layer an affine prime-linear equation. The height filtration works for ordinary maps. For length exchanges use the invariant commutator filtration of Section~\ref{Special:3}, with empty Levi diagram, also in characteristic three. For this last use the filtration argument only needs that $F$ permutes root groups bijectively on points. On each cycle the final equation over the closure has the form $b z^{p^j}-z=c$ with $b\ne0$, $j>0$. A fixed lift lies over the field of the split power of $F$, so solving prime-linear equations there suffices. See PW, Section 13.3, and~\cite[Lemma 64]{Lectures}.
\item Elements of $S$ have unique verifiable coordinates. A Bruhat chart in the cover uses the two relevant unipotent lists, the torus in simple coroot coordinates, and a Weyl element with a prescribed reduced expression. Use the least chart among the central translates of one lift. The center has at most rank plus four points. Torus coordinates for these points come from the Cartan matrix and roots of unity of that bounded-by-rank order. The adjoint matrices on the split Chevalley algebra distinguish the quotient elements, even in bad characteristic. The point kernel is central because it is a proper closed normal subgroup of the simple algebraic group, and central points act trivially. Verification of a chart checks fixedness upstairs before reducing by the finite center.
\item A polynomial list of outer representatives and their lifts is obtained by combining field and graph actions with diagonal representatives. In the notation $Z=Z(\mathbf G)(\overline{\mathbb F}_p)$, the diagonal part modulo inners is indexed by $Z/\{z^{-1}F(z):z\in Z\}$. The conjugating torus representatives solve $t^{-1}F(t)=z$. Ordinary diagram cycles reduce to semilinear scalar equations over extensions of degree polynomial in the center size and diagram order. The special cases have trivial geometric center. The generator matrices distinguish all the resulting automorphisms when the inner part is also specified. For the exact outer list we invoke PW, Section 13.5, which includes exceptional graph actions in the split models.
\end{enumerate}
These operations allow a unique affirmative check that an automorphism agrees with a requested action on generators. No routine for finding a word in an arbitrary matrix subgroup is being used.

\subsection{Why the digit matrices are fixed in the given basis}
We record the part of PW, Proposition 14.1, which concerns the intermediate data. Let $\theta$ be a nontrivial semisimple representation of $L$ in the given $n$-dimensional coordinates. The root matrices of rational actions $\theta_i$ of $\mathbf G$, for $0\le i<\max_\alpha\kappa_\alpha$, are uniquely specified by the tests below. The actions commute, and
\[
                  \theta(g)=\prod_i\theta_i(\Fr_p^i g)\qquad(g\in L).
\]
Here $\Fr_p$ uses the split pinning. The restriction theorem and tensor product theorem~\cite[Theorems 41 and 43]{Lectures}, \cite{SteinR} identify each absolute finite simple constituent by its dominant weight with simple-coroot coordinates in $[0,p^{\kappa_\alpha})$. For each coordinate take the base-$p$ digits, extending with zeroes. This gives a tuple of restricted highest weights and hence an external tensor product for the product of the algebraic groups. Restriction on the Frobenius diagonal gives the finite constituent. Use the same construction on every copy.

For uniqueness, an isomorphism between two such product-group extensions is an intertwiner of their equal finite actions in the given coordinates. Every such finite intertwiner acts on the multiplicity spaces alone and commutes with each constructed product action. Thus the intertwining identity implies equality of the matrices. In particular there is no need to choose a basis within a space of repeated constituents.

Here is how the verification preserves this conclusion. Compute the algebra generated by the proposed finite generator matrices over a common field containing the input and split parameter fields. Require semisimplicity by Section~\ref{tools}. Require all root polynomial coefficients to lie in this algebra. On each digit check the Chevalley presentation by polynomial identities, including torus multiplicativity and the rank-one relation where needed~\cite[Theorem 8]{Lectures}. Inverses of unipotent factors use negated parameters. Check cross-digit commutation, the finite generator evaluations and the permitted weights on the common positive-unipotent fixed vectors. The last test uses Laurent coefficients of the simple coroots on that space. Only exponents $0,\ldots,p-1$ are permitted in digit $i<\kappa_\alpha$ and only zero afterwards.

The root identities give rational actions, by regularity on the open cell and translation. Their joint span after extension to the closure equals the span of the finite group. One inclusion follows from coefficient membership and the other from generator evaluation. Thus every absolute finite simple summand is stable and simple for the product group. Its highest line imposes exactly the specified weight restrictions. This gives the extensions above. Conversely the constructed actions have their coefficients in the finite span by the full matrix algebra description on the distinct simple constituents, followed by interpolation over the closure. Coefficient Frobenius for the common field preserves all tests and the original generators, so uniqueness descends every coefficient to the common field.

For the bit bound, if a restricted highest weight has simple-coroot coordinate $c<p$, lowering along that root gives $c+1$ independent weight vectors. At step $j\le c$ the raising coefficient $j(c-j+1)$ is nonzero. Hence $c\le n-1$. If $b$ is the greatest height of a positive coroot, Weyl invariance and dominance bound every coroot pairing of a weight by $b(n-1)$ in absolute value. A degree-$j$ term in a root parameter shifts weights by $j$ times the root. Its coroot pairing changes by $2j$ over the integers. The degree is therefore bounded by $b(n-1)$. This bound concerns each digit before the large Frobenius powers are applied. It is the reason the polynomial certificate of PW, Proposition 14.1, can also be used for calculations on algebraic orbits.

\begin{example}
In the natural two-dimensional representation over $\mathbb F_{p^2}$, twisting a root matrix $1+t e_{12}$ by the field automorphism gives $1+t^p e_{12}$. In the verified digits the nonconstant polynomial still has degree one, but its position changes. Thus selection by the first nontrivial digit will only be used for automorphisms known to preserve that position. The outer list handles all the other changes.
\end{example}

\section{Selecting one frame of an embedded component}\label{Frames}

Use the models of PW~\cite[Sections 13--14]{PW}. A \emph{frame} of a fixed eligible model is the tuple of images of its fixed generators giving a nontrivial homomorphism of the simply connected finite group onto the specified embedded quasisimple component. We work on the semisimple grades and with center prime to the defining characteristic as in PW. A frame can be checked unambiguously by PW Proposition 14.1.

\begin{theorem}\label{main:Frames}
From any verified frame there is an unambiguous polynomial-time computation of the same distinguished frame for its embedded component and model. There is also such a selection within each orbit of precomposition by inner automorphisms. The complete list of inner-orbit representatives has polynomial length.
\end{theorem}

This result replaces signed normalization of the frame multiplicity in PW Section 15. The running-time exponents in the bounded-rank argument below can be very large constants.

\subsection{Which equivalence must be removed?}\label{Frames:1}

Write $S$ for the simple quotient and $\Gamma=\operatorname{Aut}(S)$. By PW Sections 13.1, 13.4 and 13.5~\cite{PW}, the set of frames with a given model and image is a free transitive $\Gamma$-set under precomposition. The full outer list has polynomial size. Use its fixed lifts $\eta_i$, one per coset modulo $S=\operatorname{Inn}(S)$. An equality with a specified other frame under precomposition has a unique affirmative certificate for the automorphism taking one to the other, by its outer index and unique inner chart, evaluated on the generators. This holds even when the central kernel varies.

It suffices to normalize for a subgroup $B$ between $S$ and $\Gamma$, fixed for the model. Normalize the precompositions by every $\eta_i$ under $B$, then take the least resulting frame tuple. The set of results is the same from every frame since the outer representatives hit all right multiplication orbits under $B$. From this distinguished frame, precomposition by the same outer list gives one representative per inner orbit. Given any other frame, find its index in this list by the unique affirmative certificate just described. More explicitly, label the transported tuple by guessing an index and the inner coordinates mapping that indexed representative to the tuple. The list is complete, and freeness gives uniqueness of both guesses. No certificate of failed membership is needed. These operations also name transported inner orbits, by applying them afresh to a transported frame.

Omit duplicate type $B_r$ models in characteristic two, using the type $C_r$ pinning there in unbounded rank. For classical rank at least six use Section~\ref{Classical}. For the other models the rank has an absolute bound. Here we take $B$ to be the inner-diagonal group, the action of the fixed points of the adjoint algebraic group. This includes the inner group by the central quotient and acts by automorphisms on the simply connected finite group. The model and adjoint group conventions are those of PW Section 13. The small exceptions handled by short classes do not require frames.

\subsection{Elementary fixed-dimensional elimination}\label{Frames:2}

We give details of the algorithmic algebra used below. All fields are explicit finite fields and their algebraic closures. Factorization of a univariate polynomial has a unique polynomially verifiable transcript, by sorting the monic irreducible factors with multiplicities and checking by Frobenius powers and greatest common divisors. All uses below are deterministic with these transcripts.

\begin{lemma}\label{elim1}
With a bounded total number of scalar variables, Boolean formulas of polynomial length in polynomial equations over the algebraic closure, of polynomial degree with polynomial-size coefficients, can be projected and complemented in polynomial time for a bounded number of elimination steps. One can choose a point of a nonempty constructible set over an extension of polynomial degree. Here bounds on variables include quantified variables, or one may first process separately any independent subformulas with such bounds.
\end{lemma}

\noindent\textit{Proof.}\enspace For a conjunction of equations and inequations eliminate one variable $x$. Combine inequations into a product $g\ne0$. Split into cases according to the degree of a first nonzero polynomial $f$ required to vanish, or all equations identically zero in $x$. The latter case just requires $g$ nonzero as a polynomial. A nonzero constant equation fails. For $d=\deg f>0$ work in the $d$-dimensional quotient by $f$. Span the ideal of the other equations using their products by $1,x,\ldots,x^{d-1}$. There is a required root precisely if $g^d$ lies \emph{outside} that span. Indeed the final quotient is a product of local algebras of lengths at most $d$, and the power kills every element vanishing in all residue fields. Remainders after clearing leading coefficients have polynomial degrees and lengths by ordinary division or multiplication matrices.

For rank at least $j$ of a rectangular polynomial matrix $A$ test that
\begin{equation*}
\det(V(t)A V(u)^{\mathsf T}),\qquad V(t)_{i,a}=t^{ia},\quad 1\le i\le j,
\end{equation*}
with the respective numbers of columns and indices starting at one, is nonzero as a polynomial in $t,u$. At each specialization of the original variables, if rank is sufficient take the greedy independent $j$ rows in increasing order. Their indices are componentwise smallest among independent ordered subsets. For those rows take the greedy $j$ columns. In the double minor expansion this pair gives the unique least bidegree in lexicographic order, using the reverse pairing of exponents for the lowest monomial of each Vandermonde minor. Its coefficient is a nonzero minor up to sign. This proves the test in every characteristic. Compute the coefficients by polynomial operations, for example by division-free determinants, as there are boundedly many variables and polynomial degree bounds.

For a general Boolean formula on $m$ polynomials of degrees at most $D$ in $v$ variables there are at most $\binom{mD+v}{v}$ realizable zero patterns. The products over the nonzero positions of each pattern are independent by triangular evaluation at realizing points in order of subset size. Enumerate the patterns incrementally, retaining only feasible conjunctions. For this feasibility test one may eliminate through a bounded number of variables by the conjunction procedure, whose degree cases and rank tests are Boolean tests. To avoid circularity, use induction on the number of variables. A conjunction in $v$ variables reduces directly to a Boolean formula in $v-1$, where general feasibility has already been proved. This also gives a polynomial-size disjunction of conjunctions for projections. Complementation is ordinary Boolean negation. For a point, project successively onto one coordinate. A nonempty finite projection can be handled by factoring the nonzero polynomials in the resulting formula and testing their roots. An infinite projection misses only polynomially many points, so a fixed sufficiently large list suffices. Over a small field use a quadratic extension tower until the list fits. In odd characteristic a nonsquare can be found by starting with $-1$ and taking deterministic square roots while possible, increasing the two-part of the order at every step. In characteristic two use a trace-one element for an Artin--Schreier quadratic. The number of point coordinates here is bounded. \hfill$\square$

\begin{lemma}\label{elim2}
Suppose a set of polynomial-length vectors is the image, over the closure, of a bounded number of charts of bounded dimension with polynomial descriptions and degrees. The chart domains are given by equations and nonvanishing conditions and the coordinates by polynomials or rational functions with nonzero denominators. For a nonempty image one can select a vector depending only on the image, the fixed coordinate order and the fixed base-field conventions. Its field has polynomial degree. A preimage can be obtained as well.
\end{lemma}

\noindent\textit{Proof.}\enspace Choose coordinates in order, imposing the chosen prefix back on the original charts at every step. Project onto the next coordinate by Lemma~\ref{elim1}. The possible set is finite or cofinite. On a finite nonempty set consider the monic irreducible polynomials over the current field whose roots belong to the set. The set is defined over that field, so an entire conjugacy class is included or excluded. The polynomials are found as in Lemma~\ref{elim1} and ordered using fixed coefficient encodings. Take the first one and use its distinguished residue indeterminate in the quotient field, using the literal root in degree one. This specifies the next coordinates and arithmetic independently of the parametrization. In the cofinite case choose the first allowed value from a fixed initial list in the base field. Enlarge that field once at the outset to fit a list longer than the common bound on the number of exceptions from Lemma~\ref{elim1}. Use bounds from the common ambient format and polynomial clocks, never from specializations depending on the parametrization.

Here the number of output coordinates may be large. To bound the tower, fix any prefix and impose just its cofinite-step equalities on the original charts. This is a variety with open restrictions of bounded ambient dimension and polynomial degree, with only polynomially many irreducible components by the affine Bézout bound. For example, at each dimension cut the components not yet contained in all equations by a generic linear combination of the equations, retaining components already contained. The total degree increases by at most the maximum degree at each of boundedly many steps. Open restrictions do not increase the component count.

On any such component containing a preimage of the chosen prefix, all prefix coordinates are constant. Induct along the prefix. After the preceding coordinates are constant a finite-step coordinate has finite image, hence is constant by irreducibility. The cofinite steps were imposed. This is true also on the conjugates over the enlarged base of that component for the corresponding conjugate prefixes. Different conjugate prefixes thus use distinct components. The number of distinct conjugates equals the degree generated by the prefix, which is the whole tower so far since only chosen coordinates were adjoined. This bounds all intermediate degrees. Apply Lemma~\ref{elim1} once more for a preimage. Use the first feasible chart in a fixed ordering, followed by the first passing factor and distinguished root or the first passing list member at each step. Feasibility and the finite lists are computed, so these choices leave one transcript even when there are many lifts. The auxiliary preimage can depend on the charts. Only the selected image vector and its field presentation have to agree across different parametrizations. In the application to frames, the initial coefficient field and the common bound for the exception lists are fixed by the group model and the ambient format before reading the frame. \hfill$\square$

\subsection{A geometric action with trivial point stabilizers}\label{Frames:3}

Let $\mathbf G$ be the split simply connected algebraic group of the bounded-rank model, with pinned coordinates, and let $A=\mathbf G_{\rm ad}$ over the algebraic closure. Write $F$ for the defining endomorphism. In ordinary types $F=\gamma\operatorname{Fr}_q$ with pinned diagram permutation $\gamma$, including identity, and $q$ the model field size. In the special Suzuki and Ree types $F^2=\operatorname{Fr}_q$. These parameters refer to the group model. The tensor field may be different.

We explain the finite descriptions used over the closure. The bounded root systems have a bounded number of Bruhat charts with boundedly many scalar parameters, torus coordinates nonzero. Conjugation and equality on adjoint points are computed on the split Chevalley Lie algebra as in PW Section 13.2. Faithfulness on geometric points follows there from simplicity and the root characters. One can also use the induced action on the Lie algebra of the adjoint group with its own toral lattice. Torus weights, root strings and integral divided powers give bounded-degree Laurent expressions in these charts. For calculations on the simply connected cover one may use fixed faithful matrix models, for example the direct sum of fundamental Weyl modules. On points the kernel is central by simplicity and all fundamental weights together separate the center. The integral root subgroup matrices in these fixed modules have bounded degree, obtained by reducing the integral divided-power action. Equivalently use the bounded list of standard root words for Bruhat charts. In either case the equations for products, conjugation and pinned diagram maps have bounded chart descriptions. The adjoint quotient on points uses the torus monomials for the simple roots and the same root parameters. A central lift over the closure is therefore available by Lemma~\ref{elim1}. Polynomial-degree extensions of finite fields used temporarily may be represented in successive polynomial bases. Forming a further bounded number of such extensions costs polynomial time.

From PW Proposition 14.1~\cite{PW} take the first nontrivial digit representation $\psi_i$ of $\mathbf G$. Its existence follows since the frame is nontrivial. Its matrices on root subgroups are univariate polynomials of polynomial degree over the specified common field. The digit action is the rational representation on the \emph{given} graded coordinates. The uniqueness part of that proposition is important. In particular for $a\in A^F$, precomposing the frame by conjugation by $a$ replaces the digit action by precomposition with conjugation by $\operatorname{Fr}_p^i(a)$. Indeed choose a geometric lift $\tilde a$ of $a$. The digit formulas for the conjugated finite representation follow by conjugating each digit with $\psi_j(\operatorname{Fr}_p^j(\tilde a))$ in digit $j$, applying Frobenius before evaluation. These changes are inner on the algebraic factors, so the digit highest weights remain unchanged. The resulting digit action is the unique extension in PW Section 14.2, and nontrivial digit positions remain the same.

Undo the $i$-th field twist on the coefficients, using inverse Frobenius in the common field, leaving the root indeterminates unchanged. Denote the resulting algebraic representation by $v$. Write $v\cdot a$ for precomposition by conjugation by $a$. This is a right action, and reduction to $v$ is now equivariant for $A^F$. The point stabilizer of $v$ under \emph{all} $A$ is trivial. A nontrivial representation of a simple connected group has central kernel on geometric points. If precomposition by an inner action fixes the representation, all commutators of a lift with the connected group land in that finite center. Connectedness makes the commutators trivial, and the element of $A$ is identity.

We store the coefficient matrices of all root polynomials. They determine a representation by root generation. The action of an arbitrary $a$ conjugates these coefficient matrices by the image of a lift of $a$, independent of the central lift since the center commutes with every root. On bounded Bruhat charts of the lift, evaluate the bounded-length root words by matrix products, using inverse words as necessary. This yields polynomial degree and polynomial size, even though the matrix sizes and digit degrees vary. The rank bound is essential here.

\subsection{Ordinary descent}\label{Frames:4}

Let $F_0=F$ in ordinary types, $F_0=\operatorname{Fr}_q$ in special types. Write $F_0=\gamma\operatorname{Fr}_q$. On representation data use the operation $\sigma$ raising coefficients to $q$ and precomposing by the inverse pinned diagram map. It satisfies
\begin{equation*}
\sigma(v\cdot a)=\sigma(v)\cdot F_0(a).
\end{equation*}
Pinned maps use the fixed root permutations and signs. Let $b$ be a polynomially bounded common multiple of the diagram order and the absolute degree of the common field of coefficients. Use the ordered tuple
\begin{equation*}
V=(v,\sigma v,\ldots,\sigma^{b-1}v).
\end{equation*}
The operation $\mathcal F$ applying $\sigma$ and shifting forward one position cyclically fixes $V$. On the geometric orbit $V\cdot A$ it acts by $F_0$ in the parameter. If the frame is changed by $x\in A^F$, then $V$ changes to $V\cdot x$ since $F_0(x)=x$.

Apply Lemma~\ref{elim2} to this orbit, with one common parameter applied to all entries. It gives a fixed tuple $W=V\cdot h$ and the unique point $h$ of $A$ giving it, using the adjoint image of any lift. Find the unique $c$ with
\begin{equation*}
\mathcal F(W)=W\cdot c .
\end{equation*}
This last calculation is performed from $W$ alone by solving for the action on its coefficient matrices in the same bounded charts. Begin over the field of $W$ with the common base conventions, independently of temporary fields used to find $h$. Since $c=h^{-1}F_0(h)$, we have $c F_0(c)\cdots F_0^{d-1}(c)=1$ for any $d$ with $F_0^d(h)=h$. A polynomial bound with a valid multiple is obtained from the degree and diagram order. For independence from the choice of $V$, compute the least positive $d$ with this product one by scanning through the common polynomial bound. Equalities of geometric points and every specified identification of finite fields can be checked on a unique transcript by choosing the least embedding among Frobenius translates.

Apply the bounded-rank Lang lemma of Section~\ref{Lang} to choose $y$ with $y^{-1}F_0(y)=c$ using only this invariant input. Then $a=h y^{-1}$ belongs to $A^{F_0}$ and
\begin{equation*}
V\cdot a=W\cdot y^{-1}.
\end{equation*}
In particular changing $V$ to $V\cdot x$ replaces $a$ by $x^{-1}a$. There is no dependence on unrelated choices of extension fields in this assertion. The unique points $h,c$ are defined over any common finite field of their input tuples by invariance under its absolute Galois group. In the first case the base includes the original common coefficient field. Also $F_0^d(y)=y$, so for $e$ the diagram order the entries of $y$ lie in the field of size $q^{de}$. Choose compatible models once for these operations, or construct the extension of the field of $W$ first for the computation of $y$ and then do all products there with its specified embeddings. The conjugating factor $a$ is in the field of size $q^e$ already in the common base. In ordinary types it now gives the required normalization under $A^F$.

\subsection{Special descent and conclusion}\label{Frames:5}

In special types $a\in A(q)$. Form $c'=a^{-1}F(a)$. This is unchanged by replacing $a$ with $x^{-1}a$ for $x\in A^F$. It satisfies $c'F(c')=1$. Apply Section~\ref{Special} in the given model to choose $u\in A(q)$ with $u^{-1}F(u)=c'$. Then $a u^{-1}\in A^F$ and again the change is by left multiplication by $x^{-1}$. The special groups here have trivial geometric center. This second step is needed because precomposition by an arbitrary $a\in A(q)$ need not preserve the finite model in this case.

In either case use the final fixed-point group element to precompose the original finite frame. To implement it, compute conjugation of the pinned finite generators in the adjoint representation, and certify the corresponding automorphism of $S$ by its unique coordinates of PW Section 13.5. Its prescribed lift gives the action on the simply connected model. The result is constant on the inner-diagonal orbit by the transformation law just proved. Generator images, the indicated extrapolated matrix data and all polynomial factorization proofs have one transcript. Section~\ref{Frames:1} now gives both selections. \hfill$\square$

\section{An unambiguous Lang solver for ordinary Frobenius maps in bounded rank}\label{Lang}

Let $k=\mathbf F_q$ and write $k_j=\mathbf F_{q^j}$ inside an algebraic closure. Use split pinned semisimple groups of bounded absolute rank, with their simply connected and adjoint models, standard root coordinates and the central map between them. These are fixed algebraic models for the finitely many root data at the given rank bound. The equations for multiplication, inversion, the central map, the adjoint action, the root groups and the pinned diagram automorphisms have bounded size and degree. One may use the fixed split Chevalley models over the integers and their reductions. In particular all torus coordinates below are coordinates in a basis of the corresponding cocharacter lattice.

Write $F=\gamma\operatorname{Fr}_q$ where $\gamma$ is a pinned diagram automorphism, possibly permuting factors. We call this an ordinary Frobenius map. For a group element $c$ write

\begin{equation*}
c_i=c F(c)\cdots F^{i-1}(c),\qquad c_0=1.
\end{equation*}

\begin{theorem}\label{main:Lang}
Given $c$ in the adjoint group over an explicit finite extension and a polynomially bounded positive integer $D$ with $c_D=1$, one can find a specified solution of
\begin{equation}
y^{-1}F(y)=c
\label{eq:Lang1}
\end{equation}

in unambiguous polynomial time. It is fixed by $F^D$. In particular it can be returned over $k_L$ for any supplied polynomially bounded multiple $L$ of $D$ and the order of $\gamma$. The same algorithm applies to a simply connected input satisfying the corresponding cocycle condition. The bit bound is polynomial in $\log q$, the field presentation lengths, $D$ and any requested output degree $L$, with the rank bound fixed. The theorem covers split groups and ordinary diagram twists in all characteristics, including unitary groups of odd matrix dimension. It makes no assertion for the Suzuki and Ree endomorphisms involving exceptional isogenies.
\end{theorem}

We use the finite-field and bounded-variable algebraic algorithms in Section~\ref{Frames} in the following precise sense. Complete factorization in finite fields and selection of a geometric point in a nonempty algebraic set described with boundedly many variables and bounded-degree equations are performed with one successful transcript, over polynomial-degree extensions. The second operation can include inequations by adjoining inverses. Field operations, compatible inclusions, linear systems and ordered traversal of finite output lists use fixed representations. Extension fields of prescribed polynomial degree may be constructed as detailed below, and embeddings selected by factoring a defining polynomial. All searches over explicit bounded lists below use the first successful entry in a fixed order. These conventions specify a single output path even when the equation has many solutions. This result does not assume a deterministic polynomial-time algorithm for finite-field factorization.

For comparison, Cohen and Murray~\cite{CM} treat the algorithmic Lang problem for split connected reductive groups in characteristic greater than three. Here we use bounded rank, seeking a unique computation transcript in all characteristics for ordinary twists. The principal issue is that $q$ itself can be exponential. Except for a bounded-field fallback, no geometric point search uses an equation of degree $q$. Frobenius on an explicit extension is evaluated by powering or used as a linear map on field coordinates.

For completeness we spell out the field construction from factorization, a reduction also treated by Shoup~\cite{Shoup}. Factor the requested extension degree by trial division and take one prime degree $\ell$ at a time over the current field $K$. If $\ell=\operatorname{char} K$, choose a basis element $b$ of nonzero absolute trace. A root of $X^\ell-X-b$ has orbit of length $\ell$ under $|K|$-power Frobenius, which translates it by that trace. Otherwise adjoin a primitive $\ell$-th root of unity by a factor of $(X^\ell-1)/(X-1)$, forming $K'/K$ of degree at most $\ell-1$. In $K'$ take successive $\ell$-th roots of this element while possible. Each step multiplies the order by $\ell$, so we reach a non-$\ell$-th power $\mu$ after polynomially many steps. A root of $X^\ell-\mu$ has orbit of length $\ell$ under $|K'|$-power Frobenius, which multiplies it by a nonidentity $\ell$-th root of unity. In this temporary field of degree $\ell[K':K]$ over $K$, solve for the subspace fixed by $|K|^\ell$-power Frobenius. This is the subfield of degree $\ell$. Choose a basis element outside $K$ and use its degree-$\ell$ minimal polynomial over $K$ to continue, discarding the extra degree factor. Thus all degrees remain polynomial.

\subsection{Preliminaries on descent}\label{Lang:1}

We can increase $D$ to a multiple accommodating all currently required field degrees and the order of $\gamma$. The norm remains one on multiples. If $F$ cycles $s$ factors, solve on one factor for $F^s$ with right side the corresponding component of $c_s$. Its period divides the enlarged $D/s$ in the sense that the product over that many iterates is one. The other components are forced successively by $F(y)=yc$. The last such equation is exactly the first component equation for $F^s$, by iterating the recurrence. The Frobenius on that factor is an ordinary pinned Frobenius with field size $q^s$. This reduces to one simple type.

For an adjoint input take a lift $C$ to the simply connected group by the bounded-variable procedure. Central isogenies are surjective on geometric points even when inseparable. After increasing the period so that $F^D(C)=C$, the corresponding product $C_D$ is central. Replace $D$ by a multiple killing this product, at cost at most the order of the center on geometric points, bounded in fixed type. We now work upstairs with $C_D=1$. The solution projects to the required adjoint solution. For a simply connected input take $C=c$ directly. In either case iterating \eqref{eq:Lang1} gives $F^i(y)=yc_i$ in the requested group, hence the original period assertion regardless of the auxiliary extensions. Coordinates of the projected answer can be pulled back along a chosen inclusion by linear algebra.

We will use elementary semilinear descent. If a $\sigma$-semilinear operator $A$ on $E^h$ satisfies $A^d=1$ for $E/K$ cyclic finite of degree $d$ and $\sigma$ a generator, the fixed vectors span $E^h$ over $E$. Indeed an $E$-linear functional $f$ killing all fixed vectors kills $\sum_{i=0}^{d-1} A^i(\lambda v)$ for every $\lambda,v$. Independence of the distinct field automorphisms as functions of $\lambda$ yields $f(v)=0$. One can take an $E$-basis of fixed vectors by solving a linear system over $K$ and retaining independent vectors. In such a basis the full fixed space consists of the $K$-linear combinations. For finite fields independence also follows by writing the automorphisms as distinct powers of the base field Frobenius and using the polynomial root bound.

When $q$ is bounded by a constant depending only on the type, solve \eqref{eq:Lang1} directly by the bounded-variable procedure. Existence follows from Lang's theorem~\cite{Lang} for the connected group over the finite field with the indicated rational structure. This handles all fields too small for the fixed grids below.

\subsection{Solving the torus equation}\label{Lang:2}

We give the correction step first. Let $T$ be a torus with known split coordinates on which $F$ acts by

\begin{equation*}
F(x)=W(x^{[q]}),
\end{equation*}

where $W$ denotes the monomial automorphism of a finite-order integral matrix and $x^{[q]}$ takes coordinatewise $q$-th powers. The dimension and the order $m$ of $W$ are bounded. Suppose $a\in T$ has product one over a known polynomial number $L$ of iterates. Take $L$ divisible by $m$ and the coordinate field degree by passing to a multiple. Write $a_i=\prod_{j<i}F^j(a)$ and $N_m(v)=\prod_{i<m}F^i(v)$, starting at zero. We seek $F(u)=au$.

First find $v$ satisfying $F^m(v)=a_m v$ over $k_L$. In split coordinates $F^m$ is coordinatewise $q^m$-powering. Each coordinate of $a_m$ has scalar norm one down to $k_m$ by $a_L=1$. The nonzero solutions follow by one-dimensional semilinear descent, applied to $a_m^{-1} F^m$ coordinate by coordinate.

A true solution $u_*$ exists over the closure, since the monomial map $u\mapsto F(u)/u$ has matrix $qW-I$ of nonzero determinant. Its adjugate reduces surjectivity to extraction of powers over the closure. The solution lies over $k_L$ by iteration. Consequently $u_*/v\in T^{F^m}=(k_m^\times)^{\dim T}$ in the chosen coordinates.

Enumerate representatives $b$ for this last group modulo $m$-th powers. For each try \emph{all} roots of

\begin{equation}
u^m=\frac{N_m(vb)}{\prod_{i=0}^{m-1} a_i}
\label{eq:Lang2}
\end{equation}

and check $F(u)=au$. Factor coordinatewise over $k_L$ and take the Cartesian product of the sets of roots there. To prove completeness write $u_*/v=b h^m$ for the representative of its class and some $h\in T^{F^m}$. Then $N_m(h)$ is $F$-fixed. Also $N_m(u_*)=u_*^m\prod_i a_i$. Thus $u_*/N_m(h)$ is both a root of \eqref{eq:Lang2} and a solution of the original equation. Taking roots for $v$ alone would not give this guarantee. For example, with $F(x)=x^{-q}$, $q$ odd and $a=1$, one may take $v$ generating $k_2^\times$. Then $N_2(v)=v^{1-q}$ generates the even-order group $T^F$ and has no square root in that group.

Here is a bounded-list construction of the representatives which avoids finding a generator of the full multiplicative group. For each prime $\ell\mid m$ compute $j=v_\ell(q^m-1)$ by division. For $j>0$ find a primitive $\ell$-th root by factoring $X^\ell-1$ and choosing any nonidentity root in fixed order. Repeatedly take an $\ell$-th root in $k_m$ until its order reaches $\ell^j$. Cyclicity ensures existence and each lift multiplies the order by $\ell$. Use exponents from zero through $\ell^{\min(j,v_\ell(m))}-1$ on the resulting generator. Products across these primes represent all classes in one coordinate, and there are at most $m^{\dim T}$ tuples. This also handles inseparable power maps since only distinct geometric roots matter.

\subsection{A stable maximal torus from the adjoint Lie algebra}\label{Lang:3}

Let $G$ be simple simply connected, $T$ its standard split maximal torus, $r$ its rank, and $F_C=\operatorname{Int}(C)F$. We first find a maximal torus stable under $F_C$. Use the Lie algebra $\mathfrak g$ of the \emph{adjoint} form, with split toral subalgebra $\mathfrak t$. On this vector space use the semilinear action

\begin{equation*}
A(X)=\operatorname{Ad}(C)\gamma_*(X^{[q]}).
\end{equation*}

Here Frobenius acts on Chevalley coordinates. This action intertwines conjugation with $F_C$. Over $k_D$ we have $A^D=1$, using the enlarged period of Section~\ref{Lang:1}. Find a basis of fixed vectors by semilinear descent.

Consider the coefficient $P(X)$ of $z^r$ in $\det(zI-\operatorname{ad}X)$. It is a nonzero polynomial of bounded degree. Indeed on $\mathfrak t$ it is up to sign the product of $d\alpha$ over all roots $\alpha$. Each root is primitive in the root lattice, being Weyl-conjugate to a simple root. This lattice is the character lattice of the adjoint torus, so each differential is nonzero even in bad characteristic. The fixed basis is a basis over the closure as well. In each of its coordinates take a grid of more than $\deg P$ distinct elements of $k$. Successive application of the univariate root bound gives an $A$-fixed $X$ with $P(X)\ne 0$.

We justify the needed conjugacy criterion. For background on conjugacy in arbitrary characteristic see~\cite{Humphreys}. Every element of $\mathfrak g$ belongs to the Lie algebra of a Borel subgroup over the closure. Indeed the incidence variety of such pairs is closed over the flag variety, being the vector subbundle associated to the standard Borel Lie algebra. Its projection to $\mathfrak g$ is closed by properness of the flag variety. It contains a dense subset since the conjugation map from the adjoint group times $\mathfrak t$ has surjective differential at $(1,H)$ for $P(H)\ne0$. The torus directions give $\mathfrak t$ and the brackets with $H$ give all root spaces. This proves the assertion.

In a standard Borel write the conjugate of $X$ as $H$ plus positive root components. Ordering by height makes the bracket operator triangular with the same diagonal as $\operatorname{ad}H$. Hence $P(H)\ne0$. Conjugation by the root group $x_\alpha(u)$ changes the component at a positive root $\alpha$ by $-u\,d\alpha(H)$ in its root basis and otherwise affects only higher components. This follows from the root group differential and the torus weights, since a positive power $u^i$ applied to a weight $\beta$ contributes at weight $\beta+i\alpha$. Eliminate the positive components in increasing height. Thus one can select $g\in G$ and $H\in\mathfrak t$ with $X=\operatorname{Ad}(g)H$ by bounded-degree geometric equations, using surjectivity of the central map on geometric points.

In the adjoint group the identity component of the reduced stabilizer of $X$ is the conjugate of the standard torus by $g$. It contains that torus and its tangent dimension is at most $r$ by the root decomposition. It is stable under $F_C$ since $A(X)=X$. Its full inverse image on geometric points is $S=gTg^{-1}$, also stable. Thus $g^{-1}C F(g)$ normalizes $T$. Test the finitely many standard Weyl representatives modulo $T$ to obtain its Weyl element $w$. In the coordinates transported to $S$ by $g$, the action of $F_C$ is exactly $W\operatorname{Fr}_q$ for $W=w\gamma$, of bounded order $m$.

\subsection{A regular rational element in the twisted torus}\label{Lang:4}

Use coordinates on $S$ as above. We want $t\in S^{F_C}$ with no root taking value one and with trivial Weyl stabilizer. Form a bounded list of nonzero characters consisting of the roots and, for each nonidentity Weyl element $v$, a character $\chi-v\chi$ with $\chi$ a basis character moved by $v$. It suffices that every listed character avoid the value one. Then the identity component of the reduced centralizer of $t$ is $S$, by the tangent dimension bound from the root decomposition. Every centralizing element normalizes that component and its Weyl element fixes $t$. Thus $C_G(t)=S$ on geometric points.

Take the coordinates of $t$ to be

\begin{equation*}
N_m(x)=\prod_{i=0}^{m-1}W^i(x^{[q^i]}),\qquad x\in(k_m^\times)^r .
\end{equation*}

They are $F_C$-fixed. To enforce the tests with a bounded grid, expand $x_j=\sum_{\ell=1}^m b_\ell X_{j\ell}$ in a $k$-basis of $k_m$, using variables in $k$. Then $x_j^{q^i}$ is represented on this grid by the linear form $\sum_\ell b_\ell^{q^i}X_{j\ell}$. All $rm$ forms are independent over the closure by independence of the field embeddings, applied to each basis. In these independent variables each listed character on the norm is a nonconstant Laurent monomial, since its $i=0$ exponents already form a nonzero vector. Clearing denominators in its difference from one gives a nonzero polynomial. Multiply these polynomials and all the linear forms to exclude zeros. The product has bounded degree independent of $q$, as all the integral matrices and exponents come from fixed finite lists. A grid over $k$ larger in each coordinate than that degree therefore supplies the required $t$. The small-field case was covered in Section~\ref{Lang:1}.

\subsection{Descent by a section of regular classes}\label{Lang:5}

First suppose no two simple roots in the same $\gamma$-orbit are adjacent. This holds for all simple types under consideration except the nontrivial diagram twist of $A_{2a}$. Order the simple roots with each orbit contiguous. Take the section

\begin{equation*}
\mathcal N=\prod_{\alpha\ \mathrm{simple}} x_\alpha(\overline k)\,n_\alpha,
\end{equation*}

where $n_\alpha$ are the pinned representatives of simple reflections. Since the factors from any one orbit commute and the pinning is preserved, $F(\mathcal N)=\mathcal N$. By Steinberg's cross-section theorem~\cite[Theorem 1.4]{SteinSection}, in a simply connected group the section meets each regular conjugacy class in precisely one point.

Find $y_0\in G$ and $z\in\mathcal N$ satisfying $y_0t y_0^{-1}=z$ by geometric equations with the section parameters included. Since $CF(t)C^{-1}=t$, this class is $F$-stable. Uniqueness gives $F(z)=z$ with no Frobenius equation in the geometric search. Put

\begin{equation*}
S_0=C_G(z)=y_0 S y_0^{-1},\qquad
\delta=y_0 C F(y_0)^{-1}.
\end{equation*}

The torus $S_0$ is $F$-stable. Both $F(y_0)$ and $y_0 C$ conjugate $F(t)$ to $z$, so $\delta\in S_0$. The $F$-product of $\delta$ over $L$ terms telescopes to $y_0 C_L F^L(y_0)^{-1}=1$ when $L$ is divisible by the enlarged period and the field degree of $y_0$. In coordinates transported by $y_0g$, the matrix part of Frobenius on $S_0$ is the Weyl element of $(y_0g)^{-1}F(y_0g)$ composed with $\gamma$, as in Section~\ref{Lang:3}. Apply Section~\ref{Lang:2} to find $u\in S_0$ with $F(u)=\delta u$. Then

\begin{equation*}
F(u y_0)=u\delta F(y_0)=u y_0 C.
\end{equation*}

Thus $u y_0$ is the required upstairs solution.

\subsection{The odd-dimensional unitary case}\label{Lang:6}

For the remaining type $G=\mathrm{SL}_h$ with odd $h=2a+1$ we may bypass Sections~\ref{Lang:3}--\ref{Lang:5}. In standard pinned coordinates extend $F$ to $\mathrm{GL}_h$ by

\begin{equation*}
F(B)=J(B^\dagger)^{-1}J^{-1},\qquad B^\dagger=(B^{[q]})^{\mathsf T},
\end{equation*}

where $J$ is the symmetric antidiagonal matrix with alternating signs $1,-1,1,\ldots,1$. The alternating signs send each pinned elementary root subgroup to its partner with unchanged parameter apart from Frobenius. Then $F^2(B)=B^{[q^2]}$. Use even $D$ with $C_D=1$. Over $k_D$ find an invertible $Y_0$ satisfying

\begin{equation*}
Y_0^{[q^2]}=Y_0 C F(C).
\end{equation*}

Indeed the row operator $v\mapsto v^{[q^2]}(C F(C))^{-1}$ has $(D/2)$-th power the identity and Section~\ref{Lang:1} gives a basis of fixed rows over $k_2$ in the descent sense.

Set $U=F(Y_0)C^{-1}Y_0^{-1}$. Substituting the preceding equation gives $F(U)=U^{-1}$, hence $U$ has entries in $k_2$ and $U^{-1}J$ is Hermitian there. Seek $V\in\mathrm{GL}_h(k_2)$ with

\begin{equation*}
V U^{-1}J V^\dagger=J.
\end{equation*}

This is equivalent to $F(V)U=V$, so $Y=VY_0$ then satisfies $F(Y)=YC$.

Both nonsingular Hermitian forms can be reduced to the identity by row operations. In each remaining nonsingular summand take a basis row of nonzero norm if available. Otherwise pick two basis rows with nonzero pairing and add to the first a multiple of the second. Some multiplier from a fixed $k$-basis of $k_2$ gives nonzero norm by nondegeneracy of the trace pairing, including in characteristic two. Normalize the row and pass to its orthogonal complement by linear algebra. If $B_1,B_2$ reduce $U^{-1}J,J$ respectively to the identity by congruence, then $V=B_2^{-1}B_1$ works.

For normalization a scalar of any prescribed norm $\lambda\in k^\times$ is obtainable without enumeration of $k$. For a square use a square root in $k$. Otherwise $q$ is odd. Find an element $\mu$ generating the Sylow $2$-subgroup of $k_2^\times$ by the successive root extractions of Section~\ref{Lang:2}. Its norm generates the Sylow $2$-subgroup of $k^\times$, by cyclicity and surjectivity of norm, and is a nonsquare. Multiply $\mu$ by a square root in $k$ of $\lambda/N(\mu)$.

Finally $d=\det Y$ satisfies $d^{q+1}=1$ since $\det C=1$. Thus $B_2^{-1}\operatorname{diag}(d^{-1},1,\ldots,1)B_2$ preserves $J$ by congruence and is $F$-fixed. Left multiplication by this matrix gives a solution in $\mathrm{SL}_h$.

\subsection{Complexity and a torsor consequence}\label{Lang:7}

There are boundedly many geometric point selections, and field degrees can be combined by taking products of boundedly many polynomial bounds. Successive scalar root lifts take place in the same specified field. The number of lifts is polynomial in the bit lengths of the fields in use. All remaining searches use bounded grids, polynomial-size factor lists, field arithmetic or linear systems of polynomial size. Polynomially many successive calls to a total unambiguous procedure preserve a single successful transcript, since at each call only the unique correct continuation can survive. This proves Theorem~\ref{main:Lang}.

For example, let a free transitive right action on a geometric fiber be compatible with $F$. Given a point $p$ with $F^D(p)=p$ and its transition element $F(p)=p c$, freeness yields $c_D=1$. The point $p y^{-1}$ is $F$-fixed by \eqref{eq:Lang1}. When the transition is specified by bounded-degree equations of bounded dimension it can be found by the same geometric procedure. This gives an unambiguous rational point relative to the chosen input presentation and point selection rule. It does not assert independence from arbitrary auxiliary choices of $p$.

\begin{corollary}\label{cor:Lang}
The same conclusion holds with a fixed equivariant central isogeny
\begin{equation*}
\pi\colon G_{\mathrm{sc}}\times T_1\longrightarrow H
\end{equation*}
in bounded-degree models, where $G_{\mathrm{sc}}$ is as in the theorem and $T_1$ is a torus of fixed dimension with Frobenius as in Section~\ref{Lang:2}, using a fixed finite list of integral matrices. For the output field take a period multiple also divisible by the order of the torus matrix and the diagram order upstairs. This includes intermediate semisimple quotients equipped with their induced ordinary Frobenius.
\end{corollary}

\noindent\textit{Proof.}\enspace Lift the input to a geometric point $C$ of the product by solving the equations of $\pi$. Take a multiple $D'$ of $D$ divisible by the upstairs field degree and both automorphism orders. Then $F^{D'}(C)=C$ and $C_{D'}$ belongs to the geometric kernel of $\pi$. Its order is bounded by the fixed isogeny degree. Multiplying $D'$ by the factorial of that bound kills the product by repetition. Solve in the two factors by Theorem~\ref{main:Lang} and Section~\ref{Lang:2}, then project. The answer downstairs is $F^D$-fixed by \eqref{eq:Lang1}, so it is defined over the indicated output field, using the equivariant split models over the base field. \hfill$\square$

\section{Solving the order-two descent equation for the Suzuki and Ree endomorphisms}\label{Special}

Let $p=2$ in types $B_2$ and $F_4$, and $p=3$ in type $G_2$. Let $G$ be the split simply connected simple group of the indicated type over $k=\overline{\mathbb F}_p$, with split Chevalley coordinates. All arguments with subgroups use geometric points and reduced closed subgroups. In type $B_2$ the central isogeny to the adjoint group is bijective on these points and on finite-field points in characteristic two. Its inverse in coordinates can also be obtained by the unique geometric preimage. In the other two types the groups are already adjoint.

Let $\tau$ be the pinned exceptional endomorphism with $\tau^2=\operatorname{Fr}_p$. For $q=p^{2m+1}$, $m\ge0$, put
\begin{equation*}
F=\tau\operatorname{Fr}_{p^m},\qquad
F^2=\sigma=\operatorname{Fr}_q,\qquad G(q)=G^\sigma .
\end{equation*}
We use the standard description of the special isogeny, for example Sin~\cite[Section 1.2]{Sin}. The root permutation $\alpha\mapsto\alpha^*$ preserves positive roots and interchanges long and short roots. It matches the coroot system to the root system. On a long or short root subgroup the parameter map for $F$ is respectively the $p^m$ or $p^{m+1}$ power with the fixed pinning sign. In particular $F$ and its inverse on points preserve subgroup incidences. We allow the same formulas in transported split coordinates.

\begin{theorem}\label{main:Special}
Given $c\in G(q)$ with $cF(c)=1$, one can produce a solution
\begin{equation*}
y\in G(q),\qquad y^{-1}F(y)=c
\end{equation*}
in polynomial time in the explicit field description and $\log q$, using the bounded-dimensional algebraic-closure algorithm in Section~\ref{Frames}. In its unique-transcript formulation this gives a total unambiguous search on the stated inputs. With deterministic finite-field polynomial factorization the algorithm is deterministic. The characteristics here are fixed, so the latter operation itself admits deterministic polynomial time. The result applies also to given inner modifications of the pinned endomorphism whose square is $\sigma$.
\end{theorem}

The assertion concerns finding one solution. Given one solution $y$, the set of solutions is $G^F y$. Existence over the closure follows also from the Lang--Steinberg theorem, but using $F$ directly in equations over the closure could introduce degrees of order $\sqrt q$. The steps below avoid that cost.

\subsection{Operations and reductions}\label{Special:1}

The interface to Section~\ref{Frames} used here is point selection and truth testing over the algebraic closure in a fixed number of variables with bounded quantifier pattern and polynomially many polynomial-degree atoms. The coordinates of a selected point are supplied in an explicit extension of polynomial degree. The dimension, number of roots and all Weyl groups below are bounded absolutely. Bruhat coordinates give finitely many fixed-size charts, and group multiplication, inversion, root subgroups, standard parabolics and their radicals have bounded-degree descriptions there. These descriptions can equally be tested by equality in a fixed representation faithful on points. Quantifying over group elements takes only a fixed number of variables. We apply field powers with large exponents only to known elements by repeated powering or as linear maps on explicit finite fields.

For clarity, in fixed characteristic the factorization assertion follows by elementary linear algebra. For a monic $f$ over a finite extension $E$ of $\mathbb F_p$, solve $b^p=b$ in $E[X]/(f)$ by $\mathbb F_p$-linear equations. By the Chinese remainder theorem this solution space is a product of copies of $\mathbb F_p$, one per distinct irreducible factor. On each primary quotient a solution reduces to a prime-field element, and its difference from this element is nilpotent and fixed by the $p$-power map, hence zero. For each vector of a basis separate the current factors by taking gcds with $b-j$ for all $j\in\mathbb F_p$. The basis separates all distinct primary factors. A primary factor can be reduced to its irreducible base by taking $p$-th roots when its derivative vanishes, and otherwise dividing by the gcd with its derivative. This includes inseparable multiplicities.

We use two elementary reductions.

\begin{itemize}
\item If $y^{-1}F(y)=c$ over the closure, then $\sigma(y)=y c F(c)=y$. Thus no further rationality test is needed for existence. In computations the resulting point can be read back over $\mathbb F_q$ by linear algebra.
\item Suppose $a\in G(q)$ solves the equation modulo an $F$-stable normal subgroup of a group in which we are working. Set $d=a c F(a)^{-1}$. Then $d$ belongs to that subgroup and $dF(d)=1$. If $b^{-1}F(b)=d$, take $y=ba$. For a product of two groups with $F(u,v)=(\phi(v),\psi(u))$, a cocycle $(d_1,d_2)$ is solved by $(1,d_2^{-1})$, since $\phi(d_2)=d_1^{-1}$. This rule works also for tori and additive groups.
\end{itemize}

An odd-order cocycle can be solved by a power. In a fixed faithful-on-points matrix realization of degree $D$ over $\mathbb F_q$, take the odd part $M$ of $|\mathrm{GL}_D(q)|$. It has polynomial bit length and is obtained by removing powers of two. If $c^M=1$, then $y=c^{(M-1)/2}$ works since $F$ inverts $c$. Otherwise repeatedly square $c^M$ to obtain its last nonidentity power $t$ before reaching one. This is an involution centralized by $c$ and fixed by $F$. No exact element order is required.

\subsection{A stable parabolic in characteristic two}\label{Special:2}

Now $t$ is unipotent. We construct a proper $F$-stable parabolic containing $c$ by operations of bounded complexity over the closure. We give the iteration because equivariance and a bound on its length are useful here.

For a nontrivial closed unipotent subgroup $V$, write $N=N_G(V)$. The Borel--Tits theorem gives a proper parabolic $P$ with
\begin{equation*}
V\le R_u(P),\qquad N\le P.
\end{equation*}
See Borel and Tits~\cite{BT}. For clarity, every $V$ here is contained in the unipotent radical of some Borel. Indeed every finite list of its elements generates a finite $p$-group inside some split finite group $G(p^a)$, hence lies in a conjugate of the standard maximal unipotent subgroup by the Sylow theorem and the split group order formula. In the flag variety the sets of Borels whose unipotent radical contains each specified element are closed, since unipotents in a Borel lie in its radical. The finite intersection property gives the assertion for all of $V$.

Use as next subgroup $V'$ the largest normal unipotent subgroup of $N$, allowing disconnected subgroups. On points it has the bounded formula
\begin{equation*}
x\in N,\qquad
\exists B\in\mathrm{GL}_D(k)\ \forall h\in N,\quad
B^{-1} hxh^{-1} B\ \text{is upper unitriangular}.
\end{equation*}
Indeed this says that the normal subgroup generated by $x$ is unipotent. A group of unipotent matrices over $k$ is simultaneously unitriangularizable. Each finitely generated subgroup is a finite $p$-group and has a common fixed vector, and the intersection of all fixed spaces equals a finite subintersection by finite dimensionality. Induction on the quotient gives the flag. Conversely a subgroup of the unitriangular group is unipotent. Products of two normal unipotent subgroups are unipotent, since every element has $p$-power order modulo the first and then a further $p$-power kills it. This proves the formula defines the largest such subgroup. Its closure is still normal and unipotent, hence it is closed. In particular $V\le V'$.

Write $U=R_u(P)$. Then $N\cap U=N_U(V)$ is normal unipotent in $N$. If $V\ne U$, then $\dim N_U(V)>\dim V$. To see this, take a central series of $U$ by connected closed subgroups, ascending from one, and let $Z$ be the first term not contained in $V$. Such a series is obtained, in standard coordinates, by adding root groups in decreasing positive height, since commutators have greater height. Now $[U,Z]\le V$, so $Z$ normalizes $V$. The proper closed subgroup $Z\cap V$ has smaller dimension than the connected group $Z$, giving the strict increase via $VZ$. If $V=U$ then $N_G(V)=P$ and the largest normal unipotent subgroup of $P$ is $U$. Here the absence of normal unipotent subgroups in a connected reductive Levi follows by first taking the identity component. A remaining finite normal subgroup would be central and the center is of multiplicative type.

For the normalizer identity, put $P$ in standard position of type $I$. By Bruhat decomposition and normalization by $P$, any further normalizer would yield a Weyl element preserving the positive roots outside the Levi. The sum of those roots is $2\rho-2\rho_I$, using the half sums of positive roots in the whole group and in the Levi. Its simple coroot pairings are zero on $I$ and strictly positive outside $I$. Its Weyl stabilizer is exactly $W_I$ by the fundamental chamber description. Thus the Weyl element already has its representative in $P$. This also gives self-normalization of $P$, since its radical is characteristic.

Start with $V=\langle t\rangle$ and iterate. Either the normalizer is already a parabolic as above or dimension strictly increases. After at most $\dim G+1$ steps the normalizer is a proper parabolic. At each step the old normalizer normalizes $V'$, so $c$ belongs to the final parabolic. The whole construction is $F$-stable. Indeed $F$ is bijective on points, preserves closed sets in both directions since $F^2$ is Frobenius, and preserves unipotence by the $p$-power order criterion. Thus no arbitrary choice of $P$ from Borel--Tits is needed in the algorithm. All formulas for the iteration have bounded length and quantifier pattern, since $\dim G$ is an absolute constant. The normalizer condition itself is just invariance under conjugation in both directions.

\subsection{Solving inside the parabolic}\label{Special:3}

Let the parabolic just found be $P$. Its type $I$ is stable under the diagram permutation since $F(P)=P$. To identify a representative, use the Bruhat cells of $G/P_I$ for the standard parabolic $P_I$. For each shortest representative $w$ of a coset modulo $W_I$, the points of that cell have the unique form
\begin{equation*}
u\dot w P_I,\qquad u\in U^+\cap \dot w U^- \dot w^{-1}.
\end{equation*}
Here $U^\pm$ are the opposite maximal unipotent subgroups. The minimal length condition means $w$ takes positive Levi roots to positive roots, so the inversion subgroup displayed is also the one obtained using the opposite parabolic radical. Check the equality $P=(u\dot w)P_I(u\dot w)^{-1}$ by bounded formulas, enumerating the finitely many types and cells. Self-normalization of $P_I$ makes the coset unique.

The cell index $w$ is fixed by the diagram permutation because $F$ preserves the coset. Use the standard simple reflection representatives from the pinning. In characteristic two their image under $F$ is the representative of the permuted simple reflection. Braid relations make $\dot w$ independent of a reduced expression, hence $F(\dot w)=\dot w$. The displayed subgroup for $u$ is stable and uniqueness gives $F(u)=u$. Thus $g=u\dot w$ is $F$-fixed, in particular rational. Conjugate $c$ by $g^{-1}$, solve inside $P_I$ and conjugate back. This step uses any Bruhat cell containing the desired point, with no open-cell assumption.

Write $P_I=L_I U_I$ with standard Levi and radical. Both are $F$-stable. The simply connected root datum makes the simple coroots a basis of the cocharacter lattice. Modulo the derived group $L_I'$ the coordinates on $L_I$ are the fundamental weights outside $I$ on the torus, extended trivially on the Levi root groups. Indeed $T\cap L_I'$ has precisely the coordinates generated by the coroots in $I$, and the Levi is generated by its torus and these root subgroups. In particular the quotient is split and representatives are given by the product of the outside coroots at the prescribed coordinates. The same coordinates apply to $P_I/(L_I' U_I)$.

The map $F$ pairs off these outside coroots with the specified powers on parameters, by the rank-one root formulas. Solve the quotient equations pair by pair by Section~\ref{Special:1} and lift to a rational torus element. The new cocycle lies in $L_I' U_I$. Project to $L_I'$. For type $B_2$ only the empty proper stable subset occurs. In type $F_4$ the nonempty proper options are the two end nodes together, of type $A_1\times A_1$, and the middle pair, of type $B_2$. The derived Levi has the simply connected root datum on the chosen nodes. In the first case its two $\mathrm{SL}_2$ groups are interchanged, so Section~\ref{Special:1} applies. In the second the induced map on $B_2$ is the pinned special map with square $\sigma$, and the argument recurses once. All projections and lifts use rational elements. They can be read from the unique Levi decomposition and the split coordinates, or selected by solving the corresponding bounded equations when the answer is unique. After correcting by this derived-group solution we are left with a cocycle in $U_I(q)$.

\subsubsection*{A filtration that respects the special isogeny}

Ordinary root height need not be constant on a pair of roots exchanged by $F$. We construct an invariant filtration using just the commutators that actually occur in the given characteristic.

Let $\mathcal R$ be the positive roots outside the Levi. Each ordering of the corresponding root groups gives unique product coordinates on $U_I$, by collecting in increasing height and using the triangular change of ordering. Draw arrows from $\alpha$ and $\beta$ to $\gamma$ whenever a commutator of elements of the root groups for $\alpha,\beta$ has a nonzero $\gamma$ coordinate in some such ordering. Only roots $i\alpha+j\beta$ with positive integers $i,j$ can occur. This follows from the Chevalley commutator formula and remains true on reordering since new terms again have weights which are positive combinations of the previous ones. Equivalently the polynomial coordinate of the commutator is torus homogeneous and vanishes when either argument is zero.

Thus the arrows strictly increase ordinary height, and the graph is acyclic. Applying $F$ to a product expression permutes its ordering and sends nonzero parameters to nonzero parameters. Bijectivity on points shows that $\alpha\mapsto\alpha^*$ preserves the directed graph. These finite data may be obtained by the bounded tests above, without presuming any commutator constant survives reduction modulo two.

Give each root level equal to the longest directed path ending there, counted in edges. For $j\ge0$ let $U_j$ be generated by the root groups of level at least $j$, so $U_0=U_I$. They are normal in $U_I$ and $F$-stable. Indeed a commutator involving one such root has all terms at level at least $j+1$. Collection therefore stays within the specified roots, and unique product coordinates give
\begin{equation*}
[U_I,U_j]\le U_{j+1},\qquad
U_j/U_{j+1}\simeq\prod_{\text{level }j} \mathbb G_a .
\end{equation*}
On rational points all the displayed coordinates and the product lifts are available over $\mathbb F_q$. In each quotient the action pairs off the factors, since $*$ interchanges lengths. Solve by the additive version of Section~\ref{Special:1}, lift in a fixed order, and correct the cocycle. The filtration terminates after at most $|\mathcal R|$ layers. This completes the characteristic-two cases.

\subsection{Characteristic three}\label{Special:4}

Let $\alpha,\beta$ be the short and long simple roots of $G_2$ respectively. In this type the simple roots form a basis of the character lattice. Let $t_0$ be the torus element satisfying
\begin{equation*}
\alpha(t_0)=\beta(t_0)=-1 .
\end{equation*}
Then $F(t_0)=t_0$ by the formulas on simple root groups, since all parameter powers are odd. Every involution is conjugate to $t_0$ over the closure. Indeed an involution is semisimple and hence lies in a maximal torus. On the three nonidentity sign pairs in the split torus the two simple reflections act transitively, as the two off-diagonal Cartan entries are odd.

\subsubsection*{The centralizer on points}

A positive root is trivial on $t_0$ exactly when its height is even. The two such roots are
\begin{equation*}
\gamma=\alpha+\beta,\qquad \eta=3\alpha+\beta .
\end{equation*}
They are orthogonal, the first short and the second long. Their rank-one subgroups commute by the root relations, and $F$ interchanges them. They generate $C_G(t_0)$, as can be seen directly in Bruhat coordinates. Write an element as $u\dot w a v$ with $a\in T$, $v\in U^+$ and $u$ in the inversion subgroup of $w$. Conjugation by $t_0$ preserves both unipotent coordinate groups and changes the torus coordinate by $w^{-1}(t_0)t_0^{-1}$. Uniqueness requires $w(t_0)=t_0$ and only roots trivial on $t_0$ in the two unipotent parts. The Weyl stabilizer has order $12/3=4$ and is generated by the two orthogonal reflections. The two coroots span the torus on geometric points, since
\begin{equation*}
\gamma^\vee=\alpha^\vee+3\beta^\vee,\qquad
\eta^\vee=\alpha^\vee+\beta^\vee
\end{equation*}
have lattice index two. This proves the generation statement.

The two root homomorphisms therefore give a surjection
\begin{equation*}
\pi\colon\mathrm{SL}_2(k)\times\mathrm{SL}_2(k)\longrightarrow C_G(t_0).
\end{equation*}
Each rank-one map is injective since its coroot is primitive and the two root groups have the usual injective parametrizations. The intersection is central in both factors by commutation. Their central involutions are equal since both coroots evaluated at $-1$ give $t_0$. Consequently
\begin{equation*}
\ker\pi=\{(I,I),(-I,-I)\},\qquad
t_0=\pi(-I,I)=\pi(I,-I).
\end{equation*}
The two minus signs in the definition of $t_0$ refer to its simple-root values. The simultaneous central minus signs in the covering product give the identity.

In these coordinates $F$ lifts to $(u,v)\mapsto(\phi(v),\psi(u))$, where the two maps are given by the root parameter formulas on the respective rank-one subgroups. In particular
\begin{equation*}
\phi\psi=\psi\phi=\sigma
\end{equation*}
in the standard coordinates of the appropriate factor, by injectivity on each and $F^2=\sigma$. They commute with $\sigma$ and carry $-I$ to $-I$. All maps are evaluated on known points, allowing the pinning signs.

\subsubsection*{Conjugating without assuming rational lifts}

Choose $a$ over the closure with $t=a t_0 a^{-1}$ by the bounded-degree selection procedure. It need not be $F$-fixed. Put
\begin{equation*}
d=a^{-1}cF(a).
\end{equation*}
This belongs to $C_G(t_0)$ because $t$ is $F$-fixed and commutes with $c$. If $z^{-1}F(z)=d$, then $y=z a^{-1}$ solves the original equation. Crucially
\begin{equation}
d F(d)=a^{-1}\sigma(a), \label{eq:Special1}
\end{equation}
which need not be one.

Choose a lift $(A,B)$ of $d$ by $\pi$ over the closure. Take a common explicit finite field $E=\mathbb F_{q^e}$ containing the entries of $a,A,B$ and the fixed data. Use successive bounded extension selections, so $e$ is polynomially bounded. Neither a rational lift nor any section of $\pi$ on rational points is presumed.

Seek $z=\pi(u,v)$ by imposing the stronger equations upstairs
\begin{equation*}
\phi(v)=uA,\qquad \psi(u)=vB.
\end{equation*}
Eliminating $v$ gives
\begin{equation}
\sigma(u)=uD,\qquad D=A\phi(B),\qquad v=\psi(u)B^{-1}. \label{eq:Special2}
\end{equation}
The first component of $(A,B)(\phi(B),\psi(A))$ is $D$. By \eqref{eq:Special1} the product of this pair and its successive $\sigma$-transforms, in order from exponent zero through $e-1$, projects to
\begin{equation*}
a^{-1}\sigma^e(a)=1.
\end{equation*}
The pair product thus lies in the kernel of $\pi$. It follows that $D\sigma(D)\cdots\sigma^{e-1}(D)=\pm I$. Over the quadratic extension $E'=\mathbb F_{q^{2e}}$ the corresponding ordered product of length $2e$ is exactly $I$. We may form this extension by a quadratic nonsquare. For instance start at $-1$ and successively take a square root in $E$ while possible by factoring and choosing the first root in a fixed encoding. The order doubles at each step through powers of two, so a nonsquare is reached in at most $\log_2|E|$ steps.

\subsubsection*{The ordinary semilinear equation}

On row vectors in $(E')^2$ let $T(w)=\sigma(w)D^{-1}$. The ordered product just computed gives $T^{2e}=1$. Find fixed rows by linear algebra over $\mathbb F_q$. They span $(E')^2$ over $E'$. To prove this, suppose a nonzero $E'$-linear functional $\lambda$ kills them all. For every row $w$ and every $x\in E'$ the sum of the $2e$ successive $T$-iterates of $xw$ is fixed. Applying $\lambda$ yields
\begin{equation*}
\sum_{i=0}^{2e-1} x^{q^i}\lambda(T^i w)=0 .
\end{equation*}
This polynomial has degree less than $|E'|$, so each coefficient is zero. In particular $\lambda(w)=0$ for every $w$, a contradiction. This use of a trace sum does not divide by the extension degree.

Choose two independent fixed rows deterministically from a row-reduced basis. The resulting matrix satisfies $\sigma(u)=uD$, with nonzero determinant fixed by $\sigma$ since $\det D=1$. Rescale one row by the inverse determinant in $\mathbb F_q$, obtaining $u\in\mathrm{SL}_2(E')$. Equations \eqref{eq:Special2} now yield $v$ and $z$, and hence $y=z a^{-1}$. As noted in Section~\ref{Special:1}, this final element lies in $G(q)$.

\subsection{Inner modifications and complexity}\label{Special:5}

Write $F_0$ for the pinned map and suppose $F=\operatorname{Int}(g)F_0$ with $g$ given and $F^2=\sigma$. On geometric points the center is trivial in all three cases. Hence $g F_0(g)=1$, so $g$ is rational. Also $cF(c)=1$ implies $(cg)F_0(cg)=1$. Solve the pinned equations for $g$ and $cg$, obtaining respectively $z_0,z_1$ with $F_0(z_0)=z_0 g$ and $F_0(z_1)=z_1 c g$. Then $y=z_0^{-1}z_1$ satisfies $F(y)=yc$.

The closure operations above have a fixed bound on their number and dimensions. In particular, the parabolic search uses the involution and conjugation formulas, and the characteristic-three alignment and lift use ordinary algebraic group operations. None asks for a solution to a polynomial of degree $q$ by dense expansion. Frobenius powers at known inputs take polynomial time in explicit fields of polynomially bounded degree. The high-degree polynomial in the spanning proof is used only as an identity. All remaining choices use fixed orderings, linear algebra or the specified unique-transcript selections. These facts prove the complexity and unambiguity assertions.

\subsection{Arbitrary polynomial periods over extensions}\label{Special:6}

\begin{corollary}\label{cor:Special}
For the pinned exceptional map, let $c$ be given in an explicit extension and suppose that
\begin{equation*}
c F(c)\cdots F^{D-1}(c)=1
\end{equation*}
for a known polynomially bounded positive integer $D$. There is a polynomial-time unique-transcript solution $y$ of $F(y)=yc$, and it satisfies $F^D(y)=y$.
\end{corollary}

Indeed $C=cF(c)$ has ordered norm one over $D$ iterates of the ordinary split Frobenius $\sigma=F^2$. The norm is just two consecutive products of length $D$ for $c$. By the ordinary Frobenius solver of Section~\ref{Lang} find $a$ with $a^{-1}\sigma(a)=C$. The element
\begin{equation*}
d=a c F(a)^{-1}
\end{equation*}
satisfies $dF(d)=a C\sigma(a)^{-1}=1$, which forces $F(d)=d^{-1}$ and $\sigma(d)=d$. Thus $d$ lies in $G(q)$ and the main theorem gives $b$ with $b^{-1}F(b)=d$. Take $y=ba$ and iterate its equation for the period assertion. All elements can be placed in a common extension of polynomial degree by the field conventions of the ordinary solver. This corollary uses the ordinary theorem only for the split map.

\section{Normalizing classical frames by one differential}\label{Classical}

Let $\mathbf G$ be a simply connected simple algebraic group over $\overline{\mathbb F}_p$ of classical rank $r\ge6$. Write $L=\mathbf G^F$ for its finite group of Lie type and $S=L/Z(L)$. Use the split and ordinary twisted classical models, taking type $C$ for type $B$ in characteristic two. The field parameter of the model is $q=p^f$. The input representation field $k$ can be a different finite field of characteristic $p$.

A frame here is the tuple on the prescribed generators of $L$ of a nontrivial semisimple representation
\begin{equation*}
\theta:L\longrightarrow\mathrm{GL}_n(k)
\end{equation*}
with central kernel. We use the frame model, field conventions and verified digit polynomials of PW~\cite[Sections 6, 13 and 14]{PW}. In particular an automorphism of $S$ has a unique lift to $L$. Frames of a specified embedded component are acted on by precomposition. No change of basis on the target of the frame is allowed.

\begin{theorem}\label{main:Classical}
For these models there is a group $B\le\operatorname{Aut}(S)$ containing $\operatorname{Inn}(S)$ and a polynomial-time computation with one successful transcript per valid frame, returning a frame $N(\theta)$ in the same $B$-orbit. Two frames for the same model give identical outputs exactly when in the same $B$-orbit. Consequently testing $\theta=N(\theta)$ with the successful transcript leaves exactly one frame per such orbit, with one accepting transcript. The running time is polynomial in the explicit model and frame sizes, including the field bit lengths. The rank need not be bounded above.
\end{theorem}

The group $B$ is the image of the natural linear similitudes, including both orthogonal components. The proof obtains a basis in the natural space up to scalar. This basis varies contravariantly with the precomposition. The final correction takes place in the natural finite field.

\subsection{Models and actions}\label{Classical:1}

Use the usual natural representation $\nu$ of the split simply connected group, passing through the natural orthogonal representation of the spin group in types $B,D$. Write $K$ for the field of the finite natural matrices and $a$ for their size.

\begin{center}\small\begin{tabular}{@{}lllp{.48\linewidth}@{}}\toprule
 Model & $a$ & $K$ & Allowed natural maps $\mathcal B$ \\
\midrule
 $A_r$ & $r+1$ & $\mathbb F_q$ & All invertible maps \\
 $\,{}^2 A_r$ & $r+1$ & $\mathbb F_{q^2}$ & Similitudes of a nondegenerate Hermitian form \\
 $C_r$ & $2r$ & $\mathbb F_q$ & Similitudes of a nondegenerate alternating form \\
 $B_r$, $p$ odd & $2r+1$ & $\mathbb F_q$ & Similitudes of the natural quadratic form \\
 $D_r,{}^2D_r$ & $2r$ & $\mathbb F_q$ & Similitudes of the split or minus quadratic form \\
\bottomrule\end{tabular}\end{center}

Similitudes multiply the form by a nonzero scalar, in $\mathbb F_q$ also for the Hermitian case. For quadratic forms use the polynomial itself, including in characteristic two.

We recall how to use these coordinates with PW, Section 13~\cite{PW} and the classical Chevalley models in Steinberg's lectures~\cite{Lectures}. Use hyperbolic pairs in the split symplectic and even orthogonal models and one extra anisotropic coordinate in odd orthogonal type. In type $A$ take adjacent elementary root matrices. The unitary graph automorphism is inverse transpose conjugated by an antidiagonal matrix with alternating signs. After a scalar adjustment its defining matrix is Hermitian, since the transpose is itself or its negative and a nonzero trace-zero scalar is available in the quadratic extension. For the minus form in type $D$, the pinned exchange of the two end nodes is induced by swapping the last hyperbolic pair, with compatible simple root signs. This exchanges the roots $\epsilon_{r-1}-\epsilon_r$ and $\epsilon_{r-1}+\epsilon_r$ and fixes the other simple root maps. Descend by the swap followed by $q$-power Frobenius. The last plane in a fixed basis consists of pairs $(z,z^q)$ and its form is $z^{q+1}$, anisotropic over $\mathbb F_q$. The other pairs are unchanged. These bases are obtained by linear equations. The split root data can use the quadratic extension even though the finite natural matrices in this last case are over $K=\mathbb F_q$.

For $g\in\mathcal B$ conjugation on natural matrices lifts to an algebraic automorphism $\alpha_g$ of $\mathbf G$ commuting with $F$. In type $A$ conjugation acts on $\mathrm{SL}$ itself, and compatibility in the unitary case is exactly the similitude identity modulo scalars. In the symplectic case conjugation preserves the symplectic group. In the orthogonal cases divide by a scalar over the closure to obtain an isometry. An isometry acts on the Clifford algebra and its spin group, inducing the required conjugation. The two scalar choices differ at most by sign, with sign acting trivially on the even Clifford algebra. Over the closure these algebraic automorphisms are inner, possibly followed in even orthogonal type by the end-node exchange. Indeed in odd orthogonal dimension a sign interchanges determinant components without affecting conjugation, and in even dimension the hyperbolic swap represents the other component of the orthogonal group, also in characteristic two. In linear type multiply a natural conjugator by a scalar to arrange determinant one over the closure. They commute with the finite structure map since on natural matrices they do so in the descended coordinates and the spin covering has central finite kernel. Indeed the discrepancy of two lifts is a morphism from a connected reduced group to this finite kernel and is trivial at the identity. These arguments give the composition law as well. They do not require surjectivity of a spin covering on finite points.

Let $B$ be the image of these automorphisms on $S$. It contains the inner group by taking $g=\nu(x)$ for $x\in L$. Projective natural matrices are faithful on $S$. In fact on the algebraic group the inverse image of the scalars is central by the same connectedness argument applied to commutators, and the center acts by scalars. For $L$ the center is the intersection with the algebraic center by PW, Section 13.1. In characteristic two the finite odd orthogonal group is modeled by the symplectic group. The odd quadratic space has a one-dimensional polar radical with nonzero quadratic value. Isometries fix its normalized vector and act symplectically on the quotient. Each symplectic map lifts uniquely by adding a radical component to its action on a complement. The discrepancy of the quadratic forms there has zero polar form, hence is a square of a linear functional over the perfect field. We use the symplectic pinning from the start in this case.

\subsection{The derivative under a change of frame}\label{Classical:2}

Let $C$ be the common field of PW, Section 14, containing $k$ and the model root field. It contains the coordinate fields just described. For all frames of one model and format choose the same degree bounds and field models. All identifications are fixed with the conventions of PW, Section 6.2~\cite{PW}. Use $[p^i]$ to denote coefficient Frobenius, including on matrices and on equations of maps in the split pinning.

By PW, Proposition 14.1 and its proof~\cite{PW}, a verified frame has unique rational digit actions $\theta_i$ in the given matrix coordinates, with commuting images, over the closure. Their restrictions along the Frobenius diagonal give $\theta$. Each absolute simple constituent has $p$-restricted highest weight in each digit. The supplied root polynomials give
\begin{equation*}
D_i=d\theta_i\colon \mathfrak g=\operatorname{Lie}(\mathbf G)\longrightarrow M_n(C).
\end{equation*}
Take linear coefficients on root spaces and use brackets of opposite roots on simple coroots. At least one $D_i$ is nonzero. Otherwise all digits would have zero differential on every highest line for the torus, forcing every restricted simple-coroot coordinate to be zero. This contradicts nontriviality. Use the least nonzero digit $i$.

For $\theta'=\theta\circ\alpha_g|_L$ one has
\begin{equation}
\theta'_i=\theta_i\circ\alpha_g^{[p^i]},\qquad
D'_i=D_i\circ d(\alpha_g^{[p^i]}).                       \label{eq:Classical1}
\end{equation}
Indeed the proposed digit actions still commute and their restrictions give the required finite action because for ordinary split Frobenius $\mathrm{Fr}_p$ one has
\begin{equation*}
\mathrm{Fr}_p^i\circ\alpha_g
=\alpha_g^{[p^i]}\circ\mathrm{Fr}_p^i .
\end{equation*}
Precomposition by the indicated algebraic automorphism changes highest weights at most by a diagram permutation, preserving the permitted range in these ordinary models. The same absolute simple summands remain simple for the product action, and the finite image is unchanged. The uniqueness argument in PW, Section 14.2, therefore identifies the proposed extension with the verified one in the original coordinates. This uses uniqueness of rational digit actions. No interpolation of a high-degree polynomial from finite root parameters is involved.

The selected digit is unchanged. Put $D=D_i$, $\nu_i=\nu^{[p^i]}$, $g_i=g^{[p^i]}$. Write $Q_i$ for the corresponding twisted form, when there is a form. Differentiating the natural intertwining identity gives
\begin{equation}
d\nu_i\big(d(\alpha_g^{[p^i]})(X)\big)=g_i\,d\nu_i(X)\,g_i^{-1}.       \label{eq:Classical2}
\end{equation}
All Lie spaces and linear equations below are taken over $C$. When using torus weights we extend scalars to the algebraic closure.

\subsection{Recovering a projective basis}\label{Classical:3}

We construct an invertible matrix $P(\theta)$ over $K$, determined up to scalar, satisfying
\begin{equation}
P(\theta\circ\alpha_g)\ \sim\ g_i^{-1} P(\theta),                  \label{eq:Classical3}
\end{equation}
where $\sim$ denotes equality up to a common nonzero scalar. All echelon bases below are taken in the actual ordered matrix coordinates. We fix a literal representative of every projective matrix by normalizing its first nonzero entry.

\subsubsection*{The possible kernels}

The kernel of $D$ is stable under the algebraic adjoint action. Its torus decomposition consists of a toral part and whole root spaces, since the algebraic root characters are distinct even when their differentials coincide. Killed roots occur in whole Weyl orbits. Killing every root kills also the simple coroots by brackets and hence the entire Lie algebra. For simply laced types this excludes killing any root. The only two-length systems here are $B$ and $C$. A killed long root forces a killed short root by bracketing with a short root whose sum with it is short. The coefficient is a unit $\pm1$ by the root string formula. A killed short root forces a killed long root by bracketing two short roots of long sum, with coefficient $\pm2$, unless $p=2$. In type $B$ the examples are $\epsilon_1+\epsilon_2,-\epsilon_2$ and $\epsilon_1,\epsilon_2$. In type $C$ take $2\epsilon_1,-\epsilon_1+\epsilon_2$ and $\epsilon_1+\epsilon_2,\epsilon_1-\epsilon_2$. Thus either the kernel is toral and central, or we are in characteristic two in type $C$ with exactly the short roots killed. Centrality in the former case follows by bracketing a toral kernel element with each root vector. This argument uses no simplicity assertion for the Lie algebra in bad characteristic.

\subsubsection*{Central kernel}

Choose the ordered echelon basis of $\operatorname{im}D$ and lift its vectors to $X_j\in\mathfrak g$ by linear equations. For every ordered pair form
\begin{equation*}
A_{jh}=d\nu_i([X_j,X_h]).
\end{equation*}
These matrices do not depend on the lifts by centrality. Their list transforms under precomposition by simultaneous conjugation $A_{jh}\mapsto g_i^{-1} A_{jh}g_i$ by \eqref{eq:Classical1}--\eqref{eq:Classical2}.

We check that they generate the entire $M_a(C)$ as a unital associative algebra. Their span is the natural differential image of $[\mathfrak g,\mathfrak g]$, since the lifts together with the kernel span $\mathfrak g$. We may check generation in split coordinates over the closure by linear rank.

\begin{itemize}
\item In type $A$ every off-diagonal unit is a bracket using an intermediate index, and their products include the diagonal units.
\item In types $C,D$ every root $\pm\epsilon_u\pm\epsilon_v$ for distinct positive indices is a sum of two such roots using a third index with opposite intermediate signs. The bracket coefficient is $\pm1$. The same argument works for the long roots in $B$. Index the natural hyperbolic basis by signed indices. For $|u|\ne|v|$ these root matrices have the form $c E_{uv}+c' E_{-v,-u}$ with both coefficients nonzero. Multiplying the matrices for $(u,w)$ and $(w,v)$ with three distinct absolute indices yields a nonzero multiple of $E_{uv}$. These units multiply to all matrix units on the paired coordinates, including opposite pairs and the diagonal. This works even when $p=2$ in $C,D$.
\item In odd orthogonal type the short roots also lie in the derived algebra by the long-short bracket above. Their natural matrices join the extra coordinate to the paired coordinates with nonzero entries in both directions, as follows by differentiating preservation of the quadratic form with the extra nonzero square term. The paired matrix units isolate these entries by left or right multiplication. Their products give the remaining diagonal unit.
\end{itemize}

Here the spin differential is used only on root matrices. The standard root parametrizations on the orthogonal group lift through the central isogeny by the corresponding root parametrizations on the spin group. Thus the displayed root matrices remain available even when the differential is not an isomorphism on toral directions. Equivalently one may reduce the integral root formulas in PW, Section 13.2~\cite{PW} before taking these products.

Expand all $A_{jh}$ in a fixed $K$-basis of $C$ and retain \emph{all} coefficient matrices over $K$, in order. These still transform by the same simultaneous conjugation, since $g_i$ is over $K$. They generate $M_a(K)$, for their algebra after extension to $C$ contains the original generators. Section~\ref{Classical:4} gives \eqref{eq:Classical3} for any such list.

\subsubsection*{Type C in characteristic two with the short roots killed}

Here $\nu_i$ identifies the Lie algebra with $\mathfrak{sp}_{2r}$ for the standard symplectic matrix $J$. If $X$ is in this algebra then $JX$ is symmetric. The linear map
\begin{equation*}
\Psi(X)=J^{-1}\operatorname{diag}(JX)
\end{equation*}
onto $C^{2r}$ has kernel $[\mathfrak g,\mathfrak g]$. In this formula $\operatorname{diag}$ returns the column of diagonal entries. Indeed the bracket has zero such diagonal by symmetry in characteristic two. All short roots are brackets as above, and brackets of opposite long roots give the individual toral coordinates. These short and toral directions constitute precisely the symmetric matrices with zero diagonal after multiplication by $J$. No nonzero combination of the long root vectors is in $\ker D$, by the torus decomposition. Thus $\ker D\subseteq[\mathfrak g,\mathfrak g]$.

Take a canonical basis of $\operatorname{im}D/D([\mathfrak g,\mathfrak g])$ by echelon reduction in the matrix space and lift it to $\mathfrak g$. Applying $\Psi$ gives a basis of $C^{2r}$ independent of the lifts. For a similitude $h$ with multiplier $\mu$ one has
\begin{equation*}
\Psi(hXh^{-1})=\mu^{-1}h^{[2]}\Psi(X).
\end{equation*}
Indeed $J hXh^{-1}=\mu h^{-{\mathsf T}}JX h^{-1}$ and the off-diagonal terms cancel on taking the diagonal. Apply the symplectic similitude identity once more, noting that $J$ has prime-field entries.

Consequently the columns just obtained transform together by $(g_i^{-1})^{[2]}$ times a common scalar in $K^\times$. Expand the columns in the fixed $K$-basis of $C$ and take the first $2r$ independent coefficient columns in order. They span over $K$ because the original columns span over $C$. The chosen indices are invariant. Apply inverse squaring entrywise to the resulting square matrix over $K$ to get \eqref{eq:Classical3}.

\subsection{A basis up to scalar from a list of matrices}\label{Classical:4}

Suppose $A_1,\ldots,A_s$ generate $M_a(K)$ and the input list changes to $h^{-1} A_j h$. Build an ordered basis of words, beginning with one and appending independent right multiples by the generators in fixed order until stable. All independence decisions and structure constants are unchanged under simultaneous conjugacy. Record the coordinates of the $A_j$ as well. On the \emph{abstract multiplication table} just obtained construct a specified isomorphism to $M_a(K)$, with one successful transcript. Let $T_j$ denote the images of the recorded generators. Solve
\begin{equation*}
A_j P=P T_j\quad(1\le j\le s).
\end{equation*}
This space is one-dimensional and every nonzero member is invertible. Indeed any two simple modules of a full matrix algebra are isomorphic, and the commutant of all matrix units is scalar. The $T_j$ have not changed, so the normalized solution changes projectively to $h^{-1}P$, as required.

For completeness we give the splitting procedure on abstract tables. For the relation between finite-algebra algorithms and polynomial factoring see R\'onyai~\cite{Ronyai}. We can factor a polynomial unambiguously by guessing the sorted monic irreducible factors with multiplicities, checking the product and using the finite-field irreducibility test. For degree $m$ over a field of order $Q$, require divisibility into $X^{Q^m}-X$ and coprimality with $X^{Q^{m/\ell}}-X$ for primes $\ell\mid m$. This follows by the subfield criterion and is checked by modular powers. The leading coefficient is treated separately. Throughout, use the first eligible factor, vector or pivot whenever a choice is needed.

On an algebra known to be $M_a(K)$, the objective is a rank-one idempotent. Return one if $a=1$. Otherwise take a nonscalar element and form its minimal polynomial by linear dependence. If reducible, evaluating a proper nonconstant factor and its complementary factor gives nonzero elements of zero product. If irreducible, this gives a subfield $T$ of degree $d>1$ dividing $a$. For $d<a$ form its centralizer by linear equations. It is $M_{a/d}(T)$ by viewing the natural space as a $T$-space. Recurse in this centralizer to obtain a nontrivial idempotent, hence a zero divisor in the original algebra.

For $d=a$ put $Q=|K|$ and find by linear equations a nonzero $b$ satisfying $bx=x^Q b$ for all $x\in T$. In the natural module, one-dimensional over $T$, such elements are exactly the scalar multiples over $T$ of the $Q$-power map. Thus $b$ is invertible and $b^a=c\in K^\times$. Find $u\in T^\times$ of norm $c^{-1}$ by the procedure in the next paragraph. Now $w=ub$ satisfies $w^a=1$. Its powers of degrees zero through $a-1$ are independent over $T$ as maps on $T$, since the powers of Frobenius are independent by the polynomial root bound. Thus $w-1$ and $1+w+\cdots+w^{a-1}$ are nonzero and have product zero.

To solve $\operatorname{N}_{T/K}(u)=z$ in degree $a$, decompose $z$ into its primary parts at primes $\ell\mid a$ and a remaining part of order coprime to $a$, by powering with Chinese remainder exponents for $Q-1$. Only primes up to $a$ are needed. On the remaining part take an $a$-th root in $K$ by exponent inversion. For a nontrivial $\ell$-part set $h=(Q^a-1)/(Q-1)$ and $e=v_\ell(h)$. Raise that part to an inverse of $h/\ell^e$ modulo the $\ell$-part of $Q-1$. Then take $\ell$-th roots in $T$ successively $e$ times by the sorted factorization test. Every intermediate root works. The starting order divides $\ell^{v_\ell(Q-1)}$, each step adds at most one to its order exponent, and $v_\ell(Q^a-1)=v_\ell(Q-1)+e$. Cyclicity proves existence at every step. The resulting $h$-th power is the desired primary part. Multiply the answers. This works also for the quadratic norm below.

Given a nonzero zero divisor $x$, solve $xyx=x$ linearly, possible by a partial inverse in the natural module. Then $xy$ is a nontrivial idempotent. Choose between it and its complement the smaller rank, using the dimensions of the corresponding left ideals and a fixed tie rule. Recurse on its corner to obtain an idempotent of rank one in the original algebra. Left multiplication on the resulting minimal left ideal, in its echelon basis, is the required isomorphism. The two possible recursive calls at a stage each have matrix size at most $a/2$, and the product of matrix size with absolute field degree never increases. Using flattened field coordinates, the entire computation has polynomial size. All choices depend only on the abstract table.

\subsection{Correction of the form and output}\label{Classical:5}

If the model is split type $A$, put $U=P$. Otherwise pull $Q_i$ back by $P$ and normalize the resulting form modulo nonzero scalar. For bilinear or quadratic forms divide its matrix entries or polynomial coefficients by the first nonzero coordinate. For Hermitian forms divide by the first nonzero vector value in the fixed test list below. This value lies in the fixed field. By \eqref{eq:Classical3} the normalized form $H$ is identical for all precompositions in $B$. We now compute, only from $H$ and $Q_i$, a specified invertible matrix $C_H$ over $K$ with
\begin{equation*}
C_H^* H\ \text{a nonzero scalar multiple of }Q_i ,
\end{equation*}
where the star denotes pullback. We detail the algorithms to ensure no hidden ambiguity from choices of isometries.

\begin{itemize}
\item For alternating forms, find the first pair with nonzero pairing in an ordered basis, scale to pairing one and pass to the orthogonal complement.
\item For Hermitian forms, test basis vectors and $e_j+c e_l$ for distinct indices and $c$ in a fixed basis of the quadratic field over the fixed field. Some value is nonzero by trace nondegeneracy. Use the same rule in each successive orthogonal complement. Scale a chosen vector to norm one by the quadratic norm computation of Section~\ref{Classical:4}. This gives the claimed list for normalization as well.
\item In odd characteristic diagonalize the quadratic form by successive nonsingular vectors and orthogonal complements. Basis vectors and their pairwise sums suffice by polarization. Obtain a nonsquare $\delta$ of $K$ by starting at $-1$ and taking a specified square root while one exists. Its order doubles at each successful step. Scale each diagonal value to $1$ or $\delta$ by square roots. A pair of $\delta$ entries can be changed to two ones, since $x^2+y^2=\delta$ gives a matrix with orthogonal columns $(x,y),(-y,x)$ of squared length $\delta$. If $-1$ is a square, solve by setting $x+\sqrt{-1}\,y=\delta$ and $x-\sqrt{-1}\,y=1$. Otherwise solve a quadratic norm in $K[\sqrt{-1}]$. Thus dimension and determinant square class give matching normal forms. Try the two scalars $1,\delta$ on $Q_i$ in order. One works since $H$ is a pullback up to scalar.
\item For even orthogonal dimension in characteristic two decompose the polar form into symplectic pairs. On each pair the quadratic polynomial is $a_0x^2+xy+b_0y^2$. If $a_0=0$ a shear makes it $xy$. Otherwise inverse scaling of the coordinates makes it $x^2+xy+a_0 b_0 y^2$. Shearing $x$ by $t y$ changes the last coefficient by $t^2+t$. By solving over the prime field reduce that coefficient to zero or a fixed element of absolute trace one. The image of $t^2+t$ is exactly the trace-zero space by its kernel size and trace nondegeneracy. In the first case factor $x(x+y)$ to obtain a hyperbolic plane. In the other case the plane is anisotropic. Two identical anisotropic planes give two hyperbolic planes. Their diagonal is a totally singular plane, and one can choose a basis of it and dual partners for the polar pairing. Make each partner singular by adding a multiple of its paired basis vector, then kill their mutual pairing by adding the other basis vector to one partner. All these choices are linear or prescribed by the quadratic values. The two remaining possibilities are distinct. The sum of $(-1)^{\operatorname{Tr}(Q(v))}$ on a plane is $|K|$ on the hyperbolic plane and $-|K|$ on the anisotropic plane, by summing over $x$ first and using $\operatorname{Tr}(x^2)=\operatorname{Tr}(x)$. The sum multiplies on orthogonal sums. Hence the reduced forms match, as every scalar is a square.
\end{itemize}

All complementary bases, solutions of linear systems, and reductions use fixed pivot orders and the root choices of Section~\ref{Classical:4}. Matching the resulting bases gives $C_H$. Set $U=P C_H$. This is a similitude for $Q_i$ and $U(\theta\circ\alpha_g)\sim g_i^{-1}U(\theta)$. Apply the inverse of $p^i$-power Frobenius on $K$ entrywise to obtain $u(\theta)\in\mathcal B$. In particular
\begin{equation*}
u(\theta\circ\alpha_g)\sim g^{-1}u(\theta).
\end{equation*}
Every scalar natural map induces the identity automorphism. It follows that
\begin{equation*}
N(\theta)=\theta\circ\alpha_{u(\theta)}|_L
\end{equation*}
is constant on each indicated orbit and belongs to that orbit, proving the two assertions on equality and selection.

For evaluation of the final tuple, guess the coordinates of the automorphism in PW, Sections 13.4--13.5~\cite{PW}, using the prescribed outer list and the unique chart for an inner element modulo center. Check on each fixed generator that the corresponding image word on projective natural matrices agrees with conjugation by $u(\theta)$. The natural matrices of these words are computed by the root formulas in the compatible fields of PW. Projective equality is checked by proportionality. Projective faithfulness and generation make the automorphism coordinates unique, and existence follows from Section~\ref{Classical:1}. The lifted automorphism on $L$ is then unique, so PW, Section 14, evaluates its image words in the frame with a single successful transcript. In particular, no arbitrary preimage of an orthogonal matrix under a spin covering is guessed.

The linear systems, word bases and coefficient expansions here are polynomial in $n,r$ and the field description lengths. The Frobenius twists are applied to entries in finite fields. Apart from the stated PW verifications, every auxiliary choice uses an ordered linear calculation or the unique polynomial factorizations above. With prescribed encodings and padding this gives precisely one computation per valid frame. \hfill$\square$

\section{Isomorphism, orders and adaptive computations}\label{Consequences}

Use $M$ and $M_{\rm tot}$ as defined in Definition~\ref{defM}. The following results use Section~\ref{FullOrder} including its structural inputs for tensors. For graphs we need only permutation group algorithms for the record.

\begin{theorem}\label{main:Consequences}
Allow dense finite-field tensor comparisons and exact stabilizer orders in our tensor model, including factorizations, or the corresponding graph observations. Include simultaneous determinant restrictions, even prescribed target values for comparisons.
\begin{itemize}
\item Positive isomorphism belongs to $M$. Both answers and arbitrary polynomial-time Boolean functions of a polynomial batch of observations belong to $M_{\rm tot}$. Each such Boolean function admits a smart reduction to Unique-SAT with at most one affirmative answer, and a globally unambiguous alternating polynomial-time algorithm. This also holds for a constant number of adaptive batches.
\item For one comparison put $L=\lfloor\log_2 |A|\rfloor$, where $A$ is the ambient product before determinant restrictions, or the symmetric group for graphs. Either decision takes at most $L+1$ smart questions and $L+2$ alternating blocks. For a $d$-way tensor of side $n$ over $\mathbb F_q$ these bounds are at most $d n^2\log_2 q+O(1)$. Binary search with an $M\cap\mathsf{coAM}$ oracle takes at most $\lceil\log_2(L+1)\rceil$ questions to make positive comparison and the exact source order available to an unambiguous machine.
\item There is a fixed total language $E\in M\cap\mathsf{coNISZK}$ such that polynomial-time nondeterministic computations with \emph{polynomially many adaptive calls} for the observations can be simulated with just \emph{one final negative answer} to $E$. Every accepting path has exactly one extension with its output preserved. There are no spurious accepting paths. In particular both decisions of every deterministic computation with such access are in $\mathsf{UP}^{E[1]}$ with negative acceptance.
\end{itemize}
\end{theorem}

Different branches may ask different questions. Acceptance requires a no answer. Here the multiplicity is \emph{one}. Uniqueness forced solely by the reported order allows an entropy test to verify all guesses at once.

\subsection{Scores, smart questions and games}\label{Consequences:1}

For tensors use Section~\ref{FullOrder}. For graphs take a subgroup of the source automorphism group represented by its canonical permutation table. Check the generators on the graph and recompute the table by successive point stabilizers and greedy coset minima. For a positive comparison attach the least transporter modulo the subgroup, by greedy sifting as in Section~\ref{tools}. In either case the reported order $m$ divides the true order $h$ and there is one record at $h$. Append sorted factors if needed, checking products and primality~\cite{AKS}. Use one encoding and fixed padding. Invalid formats can be resolved first.

The score $s=\lfloor\log_2 m\rfloor$ attains its largest value only at $h$. Requiring a positive certificate gives $M$ for comparison. Ask whether there is a word at each exact level from $L$ down to zero and stop at the first yes. All questions reached have zero or one witness, since they occur strictly above the maximum or exactly at it, or the relation is empty. This is the smart convention. Convert deterministic verifier circuits to CNF with one variable per gate and equivalences enforcing every gate. Complementing the final decision gives the same bound.

For a total record include a comparison bit $b$ and require its certificate just when $b=1$. Use $s+b$. No false positive is possible, so even adding a single bit to the score preserves strict separation from every suboptimal source record, and the optimum has the true bit. More generally sum over sources, adding the number of certified true bits. The unique maximum gives all observations. Use mixed radices across a constant number of successive batches in chronological order. Once earlier optimal batches have been fixed, the next list of queries is fixed and has one optimum. The product of a constant number of polynomial range bounds is polynomial. For a Boolean function ask separately at each descending level for each possible output, stopping at the first yes.

For an alternating game the first player must supply a record giving the desired output. Each later player must supply any record of higher score. An illegal move loses and attaining the score cap wins immediately. Since the unique optimum is available after any suboptimal move, it is the only winning move whenever a winning move exists. At the first position this holds with the output restriction. The same argument applies after false moves. Within a binary encoding of a move, if a prefix can be completed to a win then the completion must be the unique optimal word. Exactly one next bit continues it. A prefix incompatible with every winning move loses for the player writing it. Deterministic checks have only one successor. At an illegal move use a terminal outcome against the mover, also when the score cannot be increased. Thus the game is globally unambiguous, in the sense of Crasmaru et al.~\cite[Definition 1]{CGRS}. Scores from zero through $L+1$ give the stated block bound. The same paper proves $\mathsf{UAP}^{\mathsf{UAP}}=\mathsf{UAP}$, so polynomial adaptive access to bits of these observations also preserves that class.

\subsection{Increasing observations and the oracle}\label{Consequences:2}

Any polynomial-time predicate of a fixed input list of observations increasing under divisibility of orders and $0<1$ for comparison bits belongs to $M$. Indeed require that predicate on the total record. No lower record can pass on a negative instance, and on positives the unique optimum passes. It suffices that monotonicity hold on the product of ambient divisor lattices and bit sets. Exact factors may be used in computing the predicate.

For order thresholds this also gives membership in $\mathsf{coAM}$. For completeness use the full product action on the tensor data augmented by a list of nonzero field elements, one per determinant equation. The action multiplies coordinate $j$ by $\prod_i\det(g_i)^{a_{ji}}$. Put ones on the source and the required values on the target. This implements the comparison and gives the homogeneous stabilizers on both sides. The group order and sampling are elementary. For graphs use the usual permutation action.

To certify $h<t$, give a record with $m<t$ and prove that the orbit has at least $|A|/m$ points, against the alternative of at most half that many. This separation holds because $m\mid h$. Here are explicit public coins. For reported size $B=|A|/m$, take the twelfth Cartesian power of the orbit. Ask for a member mapping to zero under a uniform binary affine hash of its encoding to $\lfloor\log_2 B^{12}\rfloor-3$ bits. Membership uses action elements as witnesses. For $B\ge2$ the expected number of hits at equality is at least eight, with variance at most the mean by pairwise independence. At half size the mean is at most $16/4096$. The second moment and union bounds give constant separation. At $B=1$ equality is forced. Supply independent amplified coins for each possible hash length and amplify to error below $2^{-2L-10}$ before a union bound over claimed orders, since Merlin sees all coins first. This gives the stated binary search for $\lfloor\log_2 h\rfloor$. Guessing the unique record at that level now gives the factored order and allows unambiguous positive comparison.

Define the fixed language $E$ on lists of requests with their proposed records. An order request carries one record. A comparison carries records on \emph{both} objects, a bit, and the attached comparison certificate from the source exactly for a one. Accept invalid syntax or failed deterministic checks. On valid lists accept iff some reported order is too small or some zero bit should be one. This is in $M$ by the increasing predicate above, with fresh records inside its verifier, and a unique dummy witness on invalid strings.

\subsection{A single entropy comparison}\label{Consequences:3}

We give a total many-one reduction of the complement of $E$ to high entropy in the Entropy Approximation theorem of Goldreich, Sahai and Vadhan~\cite{GSV}. Reject invalid lists by a fixed low-entropy instance. Use the following actions and proposed stabilizer orders.

\begin{itemize}
\item For an order request use the original augmented action with report $m$.
\item For a comparison use the action on the ordered pair with independent changes and optional interchange, of size $2|A|^2$. Use report $2^b m_xm_y$. The actual order is $2^c h_xh_y$ where $c$ is the true bit. The preserving half has order $h_xh_y$, and a swapping coset exists exactly on equivalence.
\end{itemize}

Every report divides its true value since $b\le c$. All equalities hold exactly on valid lists outside $E$. Let $B$ be the product of the acting group orders divided by the reports. If $B=1$ use a fixed high-entropy instance. Otherwise the ideal entropy of twelve independent samples of the product of orbits is $12\log_2 B$ at equality and at most $12\log_2 B-12$ on any failure. Use threshold $\lfloor\log_2 B^{12}\rfloor-5$.

These are polynomial-size circuits with fair random bits to sufficient precision. Permutations use successive unused images. Invertible matrices use successive columns outside the preceding span, via echelon completion and mixed-radix indexing of the nonzero complementary vector and the free coefficients. Use one product index of range $R$ for all independent choices, including exchange. Reducing $\lceil\log_2 R\rceil+s$ bits modulo $R$ costs at most $2^{-s}$ in variation distance. Output only orbit points in fixed padded encodings. Pad with constant zeros, if necessary, to length at least $\lceil\log_2 R\rceil+10$ so that the stated threshold always lies within the output length. For output length $a$ take $s=a+10$. By coupling, the entropy change is bounded by one bit for the mismatch indicator plus $a2^{-s}$ bits for a mismatched output, hence less than two. This preserves both unit gaps. Thus $E\in\mathsf{coNISZK}$.

Simulate the original nondeterministic choices and guess the proposed answers and records as requests arise. On original acceptance ask just the one question about the accumulated list. A negative answer forces correct observations throughout, inductively fixing the actual sequence of requests for these choices. Section~\ref{FullOrder} gives one possible record at every step on this path, including for both sides of comparisons and the certificate for a true bit. Conversely these choices always give a negative answer. This proves Theorem~\ref{main:Consequences}. \hfill$\square$

The subroutines use unambiguous verification of specified records. The absence of a better record on an unrestricted input has not been certified in unambiguous polynomial time. In particular the theorem does not place unrestricted isomorphism in $\mathsf{UP}\cap\mathsf{coUP}$.

\section{Unambiguous comparison for connected stabilizers}\label{geo}
We give a setting in which the maximum can be recognized without an oracle. There are two versions. The first uses Lang's theorem to descend an isomorphism. The second uses congruences to recover an integer. The distinction matters when the hypotheses are imposed only on positive instances.

\subsection{The geometric stabilizer and its tangent space}
Interpret the arrays and the full list of homogeneous determinant equations as equations for a closed subgroup scheme $\mathcal H$ in the product of the general linear groups. Inverse entries are regular functions on this affine group. We use the \emph{specified integers} in the exponents over all field extensions. Reducing modulo $q-1$ can change the group scheme and its points over extensions. For example, $t^{q-1}=1$ over $\mathbb F_q$ holds on the entire multiplicative group of rational points but defines a finite subgroup scheme of the algebraic torus.

Put $H_j=\mathcal H(\mathbb F_{q^j})$ and let $d$ be the dimension of the reduced identity component over the algebraic closure. Linearize the equations by substituting $I+\epsilon Z_i$ with $\epsilon^2=0$. A primal slot contributes $Z_i$ on that slot and a dual slot contributes $-Z_i^{\mathsf T}$. In a character row the equation becomes $\sum_i a_{ji}\operatorname{tr}(Z_i)=0$. Hence we obtain the tangent dimension by linear algebra in polynomial time. Under smoothness it equals $d$. In characteristic $p$ the group defined in one variable by $t^p=1$ has tangent dimension one and reduced dimension zero. This explains the need for a qualification when using the linearized equations.

\begin{theorem}\label{connected}
On the promise of smooth geometrically connected source stabilizer, positive comparison has a $\UP$ verifier over all explicit finite fields. The source order also has an unambiguous polynomial-time computation on this promise. There is a comparison verifier with the stronger soundness property that it accepts no word on \emph{any} negative input, even when the geometric promise fails there.
\end{theorem}

Throughout the proof, all field extensions have explicit bases over the input field. For use in the original format they can be converted to polynomial bases over the prime field. Indeed, in a field of absolute degree $a$, for each maximal prime power $\ell^b\mid a$ take a vector of the degree-$\ell^b$ subfield outside its degree-$\ell^{b-1}$ subfield, using the first eligible member of the echelon basis. The sum of these vectors generates the field. The subgroup of order $\ell$ in the cyclic Galois group of this finite extension of $\mathbb F_p$ moves its own summand and fixes all others. Thus no nonidentity subgroup fixes the sum. For $a=1$ use the prime field directly. Linear equations then convert each coordinate via a uniquely specified power basis.

\subsection{A uniform rational point estimate}
We establish the estimate used for orders. The standard algebraic-group facts invoked below concern smooth linear algebraic groups over a perfect field. See Borel~\cite{Borel}, Conrad~\cite{Conrad} and Milne~\cite{Milne} for the structure of these groups, split unipotent filtrations, maximal tori and the Bruhat decomposition.

\begin{lemma}\label{estimate}
Let $C$ be a smooth connected affine subgroup of $\GL_n$ over $\mathbb F_Q$ of dimension $d$, and $Q\ge8\max(1,n)$. Then
\[
 Q^d(1-Q^{-1})^n\ \le\ |C(\mathbb F_Q)|\
                 \le\ Q^d(1+Q^{-1})^n/(1-n/Q).
\]
The ratio of the upper endpoint to the lower endpoint is less than two.
\end{lemma}

\begin{proof}
The smooth connected unipotent radical is defined over the field, and contributes exactly $Q$ per dimension. Indeed a smooth connected unipotent group over a perfect field has a split series with additive factors, and Lang's theorem~\cite{Lang} gives surjectivity on rational points at each step, as well as for the map to the reductive quotient. The absolute rank $r$ of that quotient is at most $n$, since a maximal torus lifts over the algebraic closure and a faithful representation of a split torus requires characters spanning its character lattice.

Choose a rational Borel and a rational maximal torus therein. To see existence, start with a Borel pair over the closure. Its Frobenius image is conjugate to it, and Lang's theorem for the connected reductive group corrects the conjugator. Put $l$ equal to the number of positive roots. The dimension of the quotient is $r+2l$. The torus order lies between $(Q-1)^r$ and $(Q+1)^r$. Indeed Frobenius on characters is $Q$ times an integral matrix of finite order. Subtract identity. The absolute determinant is the order of the fixed group by Smith reduction on the lattice, since that determinant is prime to the characteristic. The eigenvalues of the finite-order matrix have absolute value one.

The reductive group has order equal to the Borel order times
\[
                     \sum_{w\in W^{\Fr}} Q^{\ell(w)}
\]
where $W$ is the Weyl group and $\ell$ its length. Only Frobenius-stable cells of the flag variety can contain rational points. A fixed Weyl element has a rational representative by Lang's theorem on the torus. Its cell in the flag variety is then parametrized over the ground field by a smooth connected unipotent subgroup of dimension $\ell(w)$, the intersection of the positive unipotent subgroup with the corresponding conjugate of the negative one. Lang's theorem on the Borel identifies the rational points on the flag variety with the finite coset set. This proves the formula without replacing absolute length by relative length in a twisted group.

The Borel contributes the torus order times $Q^l$. The longest Weyl element is fixed and has length $l$. Multiplying by it reverses lengths. At distance $i$ from the longest element there are at most $r^i$ elements, by counting words of length $i$ in the simple reflections. Dividing the sum by $Q^l$ puts it between one and $(1-r/Q)^{-1}$, also for a torus. Combining these bounds and using $r\le n$ proves the inequalities.

Finally $(1-Q^{-1})^n\ge1-n/Q$ and $(1+Q^{-1})^n\le(1-n/Q)^{-1}$. Hence the ratio is at most $(8/7)^3<2$.
\end{proof}

For a smooth disconnected group, each Frobenius-stable geometric component has a rational point. Indeed for a chosen geometric point $g$ on that component the element $g^{-1}\Fr(g)$ belongs to the connected identity component. Apply Lang's theorem there to adjust $g$ on the right. All rational components therefore contribute the same count. Both endpoints must be multiplied by the number of Frobenius-stable geometric components.

\subsection{Descent using one extension}
First suppose that the geometric promise holds on all inputs of interest. Take the least positive $j$ for which $Q=q^j\ge8\max(1,n)$. This costs polynomial description length. The endpoints of Lemma~\ref{estimate} are explicit positive rationals with polynomial bit length. On the chosen extension require an accepted source word to have order in that interval. The true order qualifies and every proper divisor lies strictly below the interval. Thus Theorem~\ref{root} leaves a single word. Require the comparison certificate for the extended target at that word.

A comparison over the base field extends to the chosen extension. Conversely, if $g$ is a geometric comparison and $\sigma$ is the base Frobenius, then $g^{-1}\sigma(g)$ belongs to the geometric source stabilizer, including its homogeneous character constraints. Lang's theorem gives $u$ in that stabilizer with $u\sigma(u)^{-1}=g^{-1}\sigma(g)$. Hence $gu$ is a comparison over the base field. Thus the test is unambiguous on positives and sound on negatives with the given promise.

Observe that the finite-point estimate concerns the order on the extension. It gives no direct formula for the base-field order. We recover that order next.

\subsection{Recovering the integer and removing a promise on negatives}
Write $N=|A|$ for the base ambient group order and let $s$ be its bit length. Choose the first $s+1$ primes $j$ above $8\max(1,n)$. These are polynomial in $s+n$ by the elementary Chebyshev bounds~\cite{PNT} and can be listed by trial division up to a polynomial bound. Construct the corresponding fields with the preceding conventions. For each of them apply the interval test to the source alone. The cost measured in the extension data is polynomial in the original input length, even summing over all calls.

On a source satisfying the promise, we obtain one word per prime and recover $|H_j|$. The cyclic action of base Frobenius on $H_j$ has fixed subgroup $H_1$, and all other orbits have cardinality $j$. Thus
\[
                        |H_j|\equiv |H_1| \pmod j.
\]
The product of the selected primes exceeds $N$. The Chinese remainder theorem gives exactly one possible answer in $[1,N]$. Reject any inconsistent or out-of-range computation. This proves the order assertion of Theorem~\ref{connected}. It also computes the factored order by the unique certificate convention.

For comparison, insist finally on a base-field source record reporting the reconstructed integer and a successful base-field comparison on that record. On positive instances with the geometric promise all words in the construction are unique. On any negative input the last comparison test fails on \emph{every} source word by Theorem~\ref{root}, even if the earlier point estimates have no justification there. This proves Theorem~\ref{connected} and finishes Corollary~\ref{early}. The stronger soundness statement gives no uniqueness guarantee for positive inputs outside the promise.

\begin{corollary}[Component information]\label{components}
In the congruence argument one may replace smooth geometric connectedness by unambiguous access to the dimension of the reduced identity component and to the number of Frobenius-stable geometric components at each selected extension. It suffices to have these procedures correct on positives for the comparison conclusion. In particular, for smooth sources with a fixed polynomial bound on the number of geometric components, the base rational component count alone suffices as extra information.
\end{corollary}
\begin{proof}
Over the perfect base the reduced group is a smooth closed subgroup with the same field-valued points. Multiply the endpoints by the indicated component counts as above. In the polynomially bounded case choose the primes larger than that bound as well. The component permutation of base Frobenius has all cycles shorter than each chosen prime. Its $j$-th power then fixes precisely its original fixed points. Thus one number suffices throughout.
\end{proof}

\begin{example}[A finite smooth stabilizer]
Let a graph have vertex set of size $t$. On $k^t$ take the tensor of coordinatewise multiplication and the adjacency matrix regarded as an endomorphism. Over the closure every algebra automorphism permutes the primitive coordinate idempotents. The second tensor cuts this down precisely to the graph automorphisms. The tangent stabilizer is zero, because a derivation satisfies $D(e)=2eD(e)$ for each primitive idempotent and $1-2e$ is invertible. Thus the group is finite smooth with every point already rational. Its dimension is always zero. All variation in the order comes from the number of components. This example explains why smoothness by itself cannot supply the missing interval in this argument.
\end{example}

\section{What the certificate determines}
A comparison at the maximal word decides existence and returns the transporter count, since the count on a positive input is the source order. The word may represent a subspace of graded maps and verify existence inside that subspace by scalar equations. Choosing a particular solution of every scalar equation, generating the entire stabilizer, and producing a canonical tensor under changes of all bases are additional tasks.

The order bound has an independent use whenever an estimate is available. Suppose $0<a\le h_X\le b$ and $b<2a$. Restrict the source test to $a\le m\le b$. A proper divisor satisfies $m\le h_X/2\le b/2<a$, so at most one record survives and existence is assured. The strict inequality matters to this argument. If $b=2a$ then the integer $a$ can be a proper divisor of $b$. The interval may be supplied externally or computed with a unique transcript. On unrestricted inputs we instead pay for descending score queries, alternating moves or a negative answer to the final oracle question. In particular we leave membership in $\UP\cap\mathsf{coUP}$ open.

\section*{Methodology}
The mathematics and text were developed primarily with generative AI assistance. OpenAI Codex was used for proof development, comparison with earlier arguments, literature searches, writing and informal review. The results have not been formally verified or independently peer reviewed.

\end{document}